\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!45!black]{hyperref}

\hypersetup{
  pdftitle={How Many Measurement Settings Can Quantum Nonlocality Require?},
  pdfauthor={Samuil Petkov}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\relint}{relint}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Alg}{Alg}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Nset}{\mathcal{N}}
\newcommand{\Qset}{\mathcal{Q}}
\newcommand{\Lset}{\mathcal{L}}
\newcommand{\Uspace}{\mathcal{U}}
\newcommand{\ind}[1]{\mathbf{1}[#1]}
\newcommand{\Ft}{\widetilde{F}}

\title{\textbf{How Many Measurement Settings Can Quantum Nonlocality Require?}}
\author{Samuil Petkov\\[3pt]\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Consider a Bell experiment in which deleting any one of Bob's measurement settings restores a local model. Zambrini Cruzeiro and Gisin bounded the number of such settings by $K=A^X-X(A-1)$, where Alice has $X$ settings with $A$ outcomes each. We construct quantum correlations attaining this bound for every $X,A,B\ge2$, with $B$ outcomes on Bob's side. We mix a local point on a facet with a two-qubit correlation that violates the facet inequality. For this mixture the largest weight for which every deletion remains local is $5/(5+A^X B)$ when $K\ge5$. If $X=A=2$, deleting a setting leaves Bob with just one, and the maximum is $1$. We also give pure-state realizations with projective measurements. Two qubits suffice for $(X,A,B)=(3,2,2)$, and two qutrits suffice for $(2,3,2)$.
\end{abstract}

\section{When Every Setting Matters}

In a bipartite Bell experiment~\cite{Bell1964,Brunner2014}, Alice chooses a setting $x \in [X] := \{0,\dots,X-1\}$ and obtains an outcome $a \in [A] := \{0,\dots,A-1\}$, while Bob chooses a setting $y \in [Y] := \{0,\dots,Y-1\}$ and obtains an outcome $b \in [B] := \{0,\dots,B-1\}$.

The observed probabilities $p(a,b\mid x,y)$ form a \emph{behaviour}. It is local if each party can generate the outcome from the local setting and a shared random variable independent of the settings. Equivalently, it is a mixture of deterministic local responses. Their convex hull is the local polytope. A facet is a face of codimension one in its affine hull. A behaviour is nonsignalling if the distribution of either party's outcome is independent of the other party's choice of setting.

The familiar two-setting case links locality to a joint distribution~\cite{Fine82} and to the Clauser--Horne--Shimony--Holt (CHSH) inequalities~\cite{CHSH1969,AllCHSH}. Larger experiments raise a different question. A facet may involve many coefficients while effectively ignoring some settings. One can study its structure through cut polytopes~\cite{AvisIto}, symmetries~\cite{SymBell} or families with more outcomes~\cite{Masanes}. Here the test is operational. We delete one of Bob's settings and ask whether all the remaining statistics admit a local model. An \emph{input lifting} is an inequality inherited from a smaller experiment by ignoring additional settings.

Zambrini Cruzeiro and Gisin~\cite{ZCG2026} proved that beyond a threshold $K$ every facet is an input lifting from an experiment with fewer settings on Bob's side. For integers $X,A,B\ge2$ they find
\begin{equation}\label{eq:K-def}
  K = K(X,A) := A^X - X(A-1).
\end{equation}
In particular, every nonlocal nonsignalling behavior on arbitrarily many Bob settings has a nonlocal restriction to at most $K$ of Bob's settings.

To prove that $K$ cannot be lowered in the nonsignalling set $\Nset_{X,K}^{A,B}$, the authors of~\cite{ZCG2026} constructed explicit tight Bell inequalities $\Ft(p) \ge 0$ of $\Lset_{X,K}^{A,B}$ in which all $K$ Bob settings are indispensable, picked a relative-interior point $p^\circ \in \relint(\mathcal{T})$ of the facet $\mathcal{T} = \{p \in \Lset_{X,K}^{A,B} : \Ft(p) = 0\}$, and moved \emph{outwards} along the ray $p^\varepsilon = p^\circ + \varepsilon(p^\circ - p^1)$ from a local point $p^1 \in \Lset_{X,K}^{A,B}$ with $\Ft(p^1) > 0$ (Section~10 of~\cite{ZCG2026}). While small outward perturbations preserve nonnegativity of probabilities (hence stay in $\Nset_{X,K}^{A,B}$), outward affine extrapolation from a local facet point does not in general preserve quantum realizability. Consequently, Sections~2.2 and~11 of~\cite{ZCG2026} left open whether for every choice of integers $X, A, B \ge 2$ there exists a \emph{quantum} behavior that is nonlocal on all $K$ Bob settings but becomes local whenever any single Bob setting is removed (immediately settled for $X=A=2$ and any $B \ge 2$, where $K=2$ and every single-setting nonsignalling behavior is local, via zero-padded CHSH~\cite{CHSH1969}).

Leaving Bob with a single setting is a rather economical way of losing nonlocality. Can losing just one setting have the same effect when he still has eleven left? With four binary settings for Alice, $K=2^4-4=12$, so this is precisely what sharpness requires. We prove it for every choice of $X,A,B\ge2$.

\begin{theorem}[Quantum sharpness of the Bell setting bound]\label{thm:main}
Let $X, A, B \ge 2$ be integers and set $K = A^X - X(A-1) \ge 2$. There exists an explicit finite-dimensional quantum behavior $p$ with local Hilbert-space dimensions $d_A = d_B = A^X + 2$ such that:
\begin{enumerate}
  \item $p$ is nonlocal on all $K$ Bob settings $S = [K]$;
  \item for every $y_0 \in [K]$, the restriction $\pi_{S}(p)$ to $S = [K] \setminus \{y_0\}$ admits a local hidden-variable model (with weights depending on $y_0$).
\end{enumerate}
\end{theorem}

The geometric core of our proof of Theorem~\ref{thm:main} replaces outward extrapolation with an \emph{inward} convex mixture $p_\lambda = (1-\lambda)p^\circ + \lambda p_Q$. First, we show that every lifted Zambrini Cruzeiro--Gisin facet inequality $\Ft(p) \ge 0$ contains the CHSH functional identically upon assigning deterministic responses to all auxiliary settings, and is violated uniformly to $\Ft(p_Q) = -1/5 < 0$ by a single purely rational two-qubit strategy based on the $(3,4,5)$ Pythagorean triple (Section~\ref{sec:chsh}). Second, we give a completely self-contained finite-dimensional linear-algebra proof (Sections~\ref{sec:facets}--\ref{sec:main-proof}) that the saturating deterministic vertices restricted to any $S = [K] \setminus \{y_0\}$ affinely span the entire $(K-1)$-setting nonsignalling space. This yields a signed affine decomposition $\gamma_S$ of $\pi_S(p_Q)$ supported on the exact same vertices that carry strictly positive probability $\mu_S > 0$ in the diagonal quantum centroid $p^\circ$. Taking $\lambda = \min_{y_0} (1 + \sum_v |\gamma_S(v)|/\mu_S(v))^{-1} \in (0, 1]$ renders every restricted weight $w_S(v) = (1-\lambda)\mu_S(v) + \lambda\gamma_S(v)$ nonnegative while preserving $\Ft(p_\lambda) = -\lambda/5 < 0$ and explicit quantum realizability on $\C^{A^X+2} \otimes \C^{A^X+2}$. The deletion argument uses affine coordinates and rational weights. The operator identities needed for the quantum realization are a separate step.

We use the term \emph{visibility} for the weight of the two-qubit component along this specific line segment. Its threshold describes the locality of every restriction after a deletion. It is not a threshold for arbitrary admixtures of noise.

Beyond universal existence, Sections~\ref{sec:optimal-vis}--\ref{sec:irreducible} establish four structural strengthenings:
\begin{itemize}
  \item \textbf{Mixing weights (Theorems~\ref{thm:opt-vis} and~\ref{thm:B-indep}).} When $K\ge5$, a common random variable couples the local strategies and gives the threshold $5/(5+A^X B)$ for the uniform centroid. A Bell inequality after one deletion proves optimality along this segment. Balancing the probability of outcome zero against that of all the other outcomes gives the different threshold $5/(5+2A^X)$. Both thresholds are one for $K=2$.
  \item \textbf{Hilbert-space dimension reduction and pure-state realizations (Lemma~\ref{lem:hjw}, Theorem~\ref{thm:dim-red}, Proposition~\ref{prop:diag-tight}):} The ensemble representation of Hughston, Jozsa and Wootters~\cite{HJW1993} lets us reproduce the correlations of a state on $\C^{d_A}\otimes\C^{d_B}$ with a pure state of Schmidt rank $r \le \min(d_A, d_B)$. Pruning $p^\circ$ to the exact support carrying negative weights in $\gamma_S$ reduces the local dimension from $A^X + 2$ to a \emph{single pure state} in dimension $d = 2$ ($X=A=2$), $d = 2A = O(\sqrt{K})$ ($X=2, A \ge 3$, quadratic improvement over $A^2 + 2$, with $\lambda = 5/(4A+1)$), and $d = K + 1$ ($X \ge 3$, with $\lambda = 5/(2K+3)$), which we prove is tight up to at most $2$ strings within diagonal mixtures with $p_Q$.
  \item \textbf{Low-dimensional witnesses (Theorem~\ref{thm:small-dim}):} Outside the direct-sum ansatz, exact-$\Q$ constructions establish $d_{\min}(3,2,2) = 2$ (pure Pythagorean two-qubit state and rank-1 projective measurements) and $d_{\min}(2,3,2) \le 3$ (pure real full-Schmidt-rank two-qutrit state and projective measurements).
  \item \textbf{Algebraically irreducible pure-state projective realizations for all $X,A,B \ge 2$ (Theorem~\ref{thm:irred-all}):} Via two explicit operator-algebra irreducibility lemmas (Lemmas~\ref{lem:irred-partition}--\ref{lem:irred-mproj}) and a real-analytic unitary perturbation of a coherent purification on $\C^D \otimes \C^D$ ($D = A^X B(B-1) + 2$, or $D = 2$ for $K=2$), we prove that quantum sharpness is achieved for \emph{every} $X,A,B \ge 2$ by a full-Schmidt-rank pure state and projective measurements whose local $C^*$-algebras equal the full matrix algebra $M_D(\C)$ (zero classical sector).
\end{itemize}

\section{Formal Setup and Nonsignalling Coordinate Injectivity}\label{sec:setup}

Throughout, fix integers $X, A, B \ge 2$ and an integer $Y \ge 1$, and write $[n] := \{0,\dots,n-1\}$ and $[n]_+ := \{1,\dots,n-1\}$. A \emph{behavior} is a real array $p(a,b \mid x,y) \in \R$ indexed by $x \in [X]$, $y \in [Y]$, $a \in [A]$, $b \in [B]$. For any nonempty subset $S \subseteq [Y]$, write $\pi_S(p)$ for the restriction of $p$ to $[X] \times S \times [A] \times [B]$.

\begin{definition}[Quantum and local behaviors]\label{def:quantum-local}
A behavior $p$ on $[X] \times [Y]$ is \emph{finite-dimensional quantum} ($p \in \Qset_{X,Y}^{A,B}$) if there exist integers $d_A, d_B \ge 1$, a positive semidefinite complex matrix $\rho$ on $\C^{d_A} \otimes \C^{d_B}$ with $\Tr(\rho) = 1$, and positive semidefinite POVM elements $M_{a|x}$ on $\C^{d_A}$ and $N_{b|y}$ on $\C^{d_B}$ satisfying $\sum_{a \in [A]} M_{a|x} = I_{d_A}$ and $\sum_{b \in [B]} N_{b|y} = I_{d_B}$ for all $x, y$, such that
\[
  p(a,b \mid x,y) = \Tr\!\left[\rho\,(M_{a|x} \otimes N_{b|y})\right] \qquad \forall x,y,a,b.
\]
For a nonempty subset $S \subseteq [Y]$, $p$ is \emph{local on $S$} ($\pi_S(p) \in \Lset_{X,S}^{A,B}$) if there exist weights $w(\alpha, \beta) \ge 0$ indexed by $\alpha : [X] \to [A]$ and $\beta : S \to [B]$ satisfying $\sum_{\alpha, \beta} w(\alpha, \beta) = 1$ and
\[
  p(a,b \mid x,y) = \sum_{\alpha, \beta} w(\alpha, \beta)\,\ind{\alpha(x) = a}\,\ind{\beta(y) = b} \qquad \forall x \in [X],\; y \in S,\; a \in [A],\; b \in [B].
\]
\end{definition}

We first verify that $K \ge 2$ for every $X, A \ge 2$ (and in fact $K \ge 5$ whenever $(X,A) \ne (2,2)$), ensuring every omitted-setting subset $S = [K] \setminus \{y_0\}$ is nonempty.

\begin{lemma}\label{lem:K-ge-2}
For all integers $X, A \ge 2$, $X(A-1) + 2 \le A^X$, so $K = A^X - X(A-1) \ge 2$. Moreover, $K = 2$ if and only if $X = A = 2$, and $K \ge 5$ for all other integers $X, A \ge 2$.
\end{lemma}
\begin{proof}
Induct on $X \ge 2$. At $X = 2$, $A^2 - 2(A-1) = (A-1)^2 + 1$, which equals $2$ at $A = 2$ and is at least $5$ for $A \ge 3$. Assuming $X(A-1)+2 \le A^X$ for some $X \ge 2$, multiplying by $A \ge 2$ gives
\[
  A^{X+1} \ge A\bigl(X(A-1)+2\bigr) = AX(A-1) + 2(A-1) + 2 \ge (X+1)(A-1) + 2.
\]
Furthermore, $K(X+1,A) - K(X,A) = (A-1)(A^X - 1) \ge 3$ for all $X,A \ge 2$, so $K(X,A) \ge K(3,2) = 5$ whenever $X \ge 3$.
\end{proof}

Fix a nonempty subset $S \subseteq [Y]$, an arbitrary anchor $y_* \in S$, and $x_0 = 0 \in [X]$. A behavior $p$ is \emph{normalized nonsignalling on $S$} if for all $x, x' \in [X]$, $y, y' \in S$, $a \in [A]$, $b \in [B]$:
\begin{align*}
  \sum_{a, b} p(a,b \mid x,y) &= 1, &
  \sum_{b} p(a,b \mid x,y) &= \sum_{b} p(a,b \mid x,y'), &
  \sum_{a} p(a,b \mid x,y) &= \sum_{a} p(a,b \mid x',y).
\end{align*}
Every quantum behavior satisfies these identities because $\sum_a M_{a|x} = I_{d_A}$, $\sum_b N_{b|y} = I_{d_B}$, and $\Tr(\rho)=1$; likewise every deterministic behavior $\delta_{\alpha,\beta}(a,b \mid x,y) := \ind{\alpha(x)=a}\ind{\beta(y)=b}$ and every affine combination $\sum t_i \delta_{\alpha_i, \beta_i}$ with $\sum t_i = 1$ satisfies them.

Following Collins and Gisin~\cite{CollinsGisin2004}, define the real vector space
\[
  E_S := \R^{[X] \times [A]_+} \times \R^{S \times [B]_+} \times \R^{[X] \times S \times [A]_+ \times [B]_+}
\]
of dimension $D_S = X(A-1) + |S|(B-1) + X|S|(A-1)(B-1)$, and the linear coordinate map $\Phi_S(p) = (p_A, p_B, p_{AB}) \in E_S$ given by
\[
  p_A(x,a) := \sum_{b \in [B]} p(a,b \mid x,y_*), \quad
  p_B(y,b) := \sum_{a \in [A]} p(a,b \mid x_0,y), \quad
  p_{AB}(x,y,a,b) := p(a,b \mid x,y)
\]
for $x \in [X]$, $y \in S$, $a \in [A]_+$, $b \in [B]_+$.

\begin{lemma}[Coordinate injectivity]\label{lem:coord-inj}
If $p$ and $q$ are normalized nonsignalling behaviors on a nonempty subset $S \subseteq [Y]$ and $\Phi_S(p) = \Phi_S(q)$, then $p(a,b \mid x,y) = q(a,b \mid x,y)$ for all $x \in [X]$, $y \in S$, $a \in [A]$, $b \in [B]$.
\end{lemma}
\begin{proof}
Every entry of a normalized nonsignalling behavior $p$ on $S$ is uniquely determined by $\Phi_S(p) = (p_A, p_B, p_{AB})$ across the four cases of $(a,b)$:
\begin{align*}
  a \ne 0,\, b \ne 0:\quad & p(a,b \mid x,y) = p_{AB}(x,y,a,b), \\
  a \ne 0,\, b = 0:\quad & p(a,0 \mid x,y) = \sum_{b' \in [B]} p(a,b' \mid x,y) - \sum_{b' \ne 0} p(a,b' \mid x,y) \\
  &\phantom{p(a,0 \mid x,y)} = p_A(x,a) - \sum_{b' \ne 0} p_{AB}(x,y,a,b'), \\
  a = 0,\, b \ne 0:\quad & p(0,b \mid x,y) = \sum_{a' \in [A]} p(a',b \mid x,y) - \sum_{a' \ne 0} p(a',b \mid x,y) \\
  &\phantom{p(0,b \mid x,y)} = p_B(y,b) - \sum_{a' \ne 0} p_{AB}(x,y,a',b), \\
  a = 0,\, b = 0:\quad & p(0,0 \mid x,y) = 1 - \sum_{a' \ne 0} p(a',0 \mid x,y) - \sum_{b' \ne 0} p(0,b' \mid x,y)
    - \sum_{a' \ne 0,\, b' \ne 0} p(a',b' \mid x,y) \\
  &\phantom{p(0,0 \mid x,y)} = 1 - \sum_{a' \ne 0} p_A(x,a') - \sum_{b' \ne 0} p_B(y,b') + \sum_{a' \ne 0,\, b' \ne 0} p_{AB}(x,y,a',b').
\end{align*}
Thus $\Phi_S(p) = \Phi_S(q)$ implies $p = q$ entrywise on $[X] \times S \times [A] \times [B]$.
\end{proof}

\section{Facet Algebra and Full Affine Span on Deleted Settings}\label{sec:facets}

Let $\Omega := [A]^{[X]}$ be the set of Alice's deterministic response strings $\alpha : [X] \to [A]$ ($|\Omega| = A^X$). Define the subspace $\Uspace \subseteq \R^\Omega$ of \emph{additive} functions:
\[
  \Uspace := \left\{ h : \Omega \to \R \;\middle|\; \exists\, h_0 \in \R,\; u_x : [A] \to \R \text{ with } h(\alpha) = h_0 + \sum_{x \in [X]} u_x(\alpha(x)) \right\}.
\]
Absorbing $u_x(0)$ into $h_0$ yields a unique normalized representation with $u_x(0) = 0$ for all $x$: indeed, if $h_0 + \sum_x u_x(\alpha(x)) = 0$ for all $\alpha \in \Omega$ with $u_x(0) = 0$, evaluating at $\alpha \equiv 0$ gives $h_0 = 0$, and evaluating at the string taking value $a \in [A]_+$ at $x$ and $0$ elsewhere gives $u_x(a) = 0$.

Given a family of additive functions $\{\ell_y\}_{y \in [K]} \subset \Uspace$, define for each $y \in [K]$ and $\alpha \in \Omega$:
\begin{equation}\label{eq:m-g-M}
  m_y(\alpha) := \min\{0, \ell_y(\alpha)\}, \qquad
  g(\alpha) := -\sum_{y \in [K]} m_y(\alpha), \qquad
  M_y(\alpha) := \begin{cases}
    [B]_+ & \text{if } \ell_y(\alpha) < 0, \\
    \{0\} & \text{if } \ell_y(\alpha) > 0, \\
    [B]   & \text{if } \ell_y(\alpha) = 0.
  \end{cases}
\end{equation}
Because $B \ge 2$, every set $M_y(\alpha)$ is nonempty, and $b \in M_y(\alpha)$ if and only if $\ind{b \ne 0}\ell_y(\alpha) = m_y(\alpha)$. Whenever $g \in \Uspace$, write $g(\alpha) = g_0 + \sum_{x} g_x(\alpha(x))$ and $\ell_y(\alpha) = c_y + \sum_{x} u_{xy}(\alpha(x))$ (with $g_x(0) = u_{xy}(0) = 0$), and define the outcome-lifted~\cite{Pironio2005,ZCG2026} Bell functional on any behavior $p$ (fixing $y_* = 0 \in [K]$, $x_0 = 0 \in [X]$):
\begin{align}\label{eq:F-tilde}
  \Ft(p) := g_0 &+ \sum_{x \in [X]} \sum_{a \in [A]_+} g_x(a)\sum_{b \in [B]} p(a,b \mid x,y_*)
  + \sum_{y \in [K]} c_y \sum_{a \in [A]} \sum_{b \in [B]_+} p(a,b \mid x_0, y) \nonumber\\
  &+ \sum_{x \in [X]} \sum_{y \in [K]} \sum_{a \in [A]_+} \sum_{b \in [B]_+} u_{xy}(a)\, p(a,b \mid x,y).
\end{align}
On any deterministic behavior $\delta_{\alpha,\beta}$ ($\beta : [K] \to [B]$), this evaluates to
\[
  \Ft(\delta_{\alpha,\beta}) = g(\alpha) + \sum_{y \in [K]} \ind{\beta(y) \ne 0}\,\ell_y(\alpha)
  = \sum_{y \in [K]} \bigl(\ind{\beta(y) \ne 0}\,\ell_y(\alpha) - m_y(\alpha)\bigr) \ge 0,
\]
with equality if and only if $\beta(y) \in M_y(\alpha)$ for every $y \in [K]$. By affinity of $\Ft$, every local behavior $p$ on $[K]$ satisfies $\Ft(p) \ge 0$.

We isolate the three exact algebraic conditions needed from a family $\{\ell_y\}_{y \in [K]} \subset \Uspace$:
\begin{itemize}
  \item[\textbf{(A0)}] $g = -\sum_{y \in [K]} m_y \in \Uspace$, and for every $y \in [K]$ there exists $\alpha^* \in \Omega$ with $\ell_y(\alpha^*) < 0$.
  \item[\textbf{(A1)}] For every $y \in [K]$ and $h \in \Uspace$, if $h(\alpha) = 0$ whenever $\ell_y(\alpha) = 0$, then $h = \lambda \ell_y$ for some $\lambda \in \R$.
  \item[\textbf{(A2)}] If $\lambda \in \R^{[K]}$ satisfies $\sum_{y \in [K]} \lambda_y m_y \in \Uspace$, then $\lambda_y = \lambda_{y'}$ for all $y, y' \in [K]$.
\end{itemize}
Adapting Proposition~4 (Section~6.3) and Sections~7--9 of~\cite{ZCG2026}, we now give short, self-contained constructions and proofs of \textbf{(A0)}--\textbf{(A2)} for both $X = 2$ and $X \ge 3$.

\begin{proposition}[Two-setting family, $X = 2$, $A \ge 2$]\label{prop:X2}
For $X = 2$ and $A \ge 2$, identify $[K]$ with $([A]_+ \times [A]_+) \sqcup \{*\}$ (cardinality $(A-1)^2 + 1 = A^2 - 2(A-1) = K$). For $\alpha = (\alpha_0, \alpha_1) \in [A]^2$, define $r_i(\alpha) := \ind{\alpha_0 = i}$, $c_j(\alpha) := \ind{\alpha_1 = j}$, $r(\alpha) := \ind{\alpha_0 \ne 0}$, $c(\alpha) := \ind{\alpha_1 \ne 0}$, and set
\[
  \ell_{(i,j)}(\alpha) := -r_i(\alpha) + c_j(\alpha) \quad (i,j \in [A]_+), \qquad
  \ell_*(\alpha) := r(\alpha) + c(\alpha) - 1.
\]
Then $\{\ell_y\}_{y \in [K]} \subset \Uspace$ satisfies \textbf{(A0)}, \textbf{(A1)}, and \textbf{(A2)}, with $g(\alpha) = 1 + (A-2)r(\alpha) - c(\alpha)$.
\end{proposition}
\begin{proof}
Clearly each $\ell_y \in \Uspace$. Direct inspection gives $m_{(i,j)} = -r_i(1-c_j) = -r_i + r_i c_j$ and $m_* = -(1-r)(1-c) = -1 + r + c - rc$. Summing over $i, j \in [A]_+$ yields $\sum_{i,j} m_{(i,j)} = -(A-1)r + rc$, so $g = -m_* - \sum_{i,j} m_{(i,j)} = 1 + (A-2)r - c \in \Uspace$. Moreover $\ell_{(i,j)}(i,0) = -1 < 0$ and $\ell_*(0,0) = -1 < 0$, establishing \textbf{(A0)}.

For \textbf{(A1)}, write any $h \in \Uspace$ as $h(a_0, a_1) = \phi(a_0) + \psi(a_1)$ (absorbing $h_0$ into $\phi$).
\begin{itemize}
  \item Fix $y = (i, j) \in [A]_+^2$ and assume $h$ vanishes whenever $\ell_{(i,j)} = 0$. Since $i, j \ne 0$, $(0,0)$, $(a_0, 0)$ (for all $a_0 \ne i$), $(0, a_1)$ (for all $a_1 \ne j$), and $(i, j)$ all satisfy $\ell_{(i,j)} = 0$. Thus $\phi(0) + \psi(0) = 0$, $\phi(a_0) = -\psi(0) = \phi(0)$ for all $a_0 \ne i$, $\psi(a_1) = -\phi(0) = \psi(0)$ for all $a_1 \ne j$, and $\phi(i) + \psi(j) = 0$. Setting $\delta := \phi(i) - \phi(0)$, we have $\psi(j) - \psi(0) = -\phi(i) + \phi(0) = -\delta$, and checking the four cases of $(a_0 = i, a_1 = j)$ yields $h = \delta(r_i - c_j) = -\delta \ell_{(i,j)}$ uniformly for all $A \ge 2$.
  \item For $y = *$, assuming $h$ vanishes on $\{\ell_* = 0\} = \{(a_0, 0) : a_0 \ne 0\} \cup \{(0, a_1) : a_1 \ne 0\}$ gives $\phi(a_0) = -\psi(0)$ for $a_0 \ne 0$ and $\psi(a_1) = -\phi(0)$ for $a_1 \ne 0$. Letting $s := \phi(0) + \psi(0)$, checking all four cases of $(a_0 \ne 0, a_1 \ne 0)$ yields $h = s(1 - r - c) = -s\ell_*$.
\end{itemize}

For \textbf{(A2)}, define the four-point difference $\Delta_{ij} f := f(i,j) - f(i,0) - f(0,j) + f(0,0)$ for $i, j \in [A]_+$. Every $f(a_0,a_1) = \phi(a_0) + \psi(a_1) \in \Uspace$ satisfies $\Delta_{ij} f = 0$. On the other hand, directly from $m_{(k,l)} = -r_k(1-c_l)$ and $m_* = -\ind{a_0 = 0 \land a_1 = 0}$ we compute $\Delta_{ij} m_{(k,l)} = \delta_{ik}\delta_{jl}$ and $\Delta_{ij} m_* = -1$. Hence if $f = \sum_{k,l} \lambda_{(k,l)} m_{(k,l)} + \lambda_* m_* \in \Uspace$, then $0 = \Delta_{ij} f = \lambda_{(i,j)} - \lambda_*$ for every $i, j \in [A]_+$, proving all $\lambda_y$ are equal.
\end{proof}

\begin{proposition}[Multi-setting family, $X \ge 3$, $A \ge 2$]\label{prop:X3}
For $X \ge 3$ and $A \ge 2$, let $\operatorname{pred}(i) := (i - 1) \bmod X$ for $i \in [X]$. Define the $X$ coordinate lines
\[
  L_i := \bigl\{\alpha \in \Omega : \alpha(\operatorname{pred}(i)) = 1 \text{ and } \alpha(j) = 0 \;\forall j \notin \{i, \operatorname{pred}(i)\}\bigr\} \qquad (i \in [X]).
\]
Then the lines $L_0, \dots, L_{X-1}$ are pairwise disjoint, each of cardinality $A$, and the all-zero string $\alpha_{00} := (0,\dots,0) \in \Omega$ lies outside $\bigcup_{i \in [X]} L_i$. Let $U_{\mathrm{sing}} := \Omega \setminus \bigcup_{i \in [X]} L_i$, and form the partition $\mathcal{C} := \{L_0, \dots, L_{X-1}\} \cup \{\{\alpha^*\} : \alpha^* \in U_{\mathrm{sing}}\}$ of $\Omega$, which has cardinality $|\mathcal{C}| = X + (A^X - XA) = K$. For each cell $C \in \mathcal{C}$, let $J_C \subseteq [X]$ be its set of fixed coordinates ($J_{L_i} = [X] \setminus \{i\}$ with $c_{L_i, j} = \ind{j = \operatorname{pred}(i)}$; $J_{\{\alpha^*\}} = [X]$ with $c_{\{\alpha^*\}, j} = \alpha^*(j)$), and define
\[
  \ell_C(\alpha) := \sum_{j \in J_C} \ind{\alpha(j) \ne c_{C,j}} - 1.
\]
Identifying $[K]$ with $\mathcal{C}$, the family $\{\ell_C\}_{C \in \mathcal{C}} \subset \Uspace$ satisfies \textbf{(A0)}, \textbf{(A1)}, and \textbf{(A2)}, with $g(\alpha) \equiv 1$.
\end{proposition}
\begin{proof}
To check pairwise disjointness, suppose $\alpha \in L_i \cap L_k$ with $i \ne k$. If $k \ne \operatorname{pred}(i)$, then $j := \operatorname{pred}(i)$ differs from both $k$ and $\operatorname{pred}(k)$ (since $\operatorname{pred}$ is injective), forcing $1 = \alpha(j) = 0$, a contradiction. If $k = \operatorname{pred}(i)$, then $j := \operatorname{pred}(k) = \operatorname{pred}(\operatorname{pred}(i))$ differs from both $i$ and $\operatorname{pred}(i)$ because $X \ge 3$, again forcing $1 = \alpha(j) = 0$. Clearly $|L_i| = A$ (since coordinate $i$ ranges freely over $[A]$), so $|\bigcup_i L_i| = XA \le A^X$ and $|\mathcal{C}| = X + (A^X - XA) = K$. The string $\alpha_{00}$ has $\alpha_{00}(\operatorname{pred}(i)) = 0 \ne 1$, so $\alpha_{00} \in U_{\mathrm{sing}}$.

For each $C \in \mathcal{C}$, $\sum_{j \in J_C} \ind{\alpha(j) \ne c_{C,j}}$ is a nonnegative integer that equals $0$ iff $\alpha \in C$. Thus $\ell_C(\alpha) = -1$ on $C$ and $\ell_C(\alpha) \ge 0$ outside $C$, so $m_C(\alpha) = -\ind{\alpha \in C}$. Since $\mathcal{C}$ partitions $\Omega$ into nonempty cells, $g(\alpha) = -\sum_C m_C(\alpha) = 1 \in \Uspace$ and every cell $C$ contains a witness $\alpha^* \in C$ with $\ell_C(\alpha^*) = -1 < 0$, proving \textbf{(A0)}.

For \textbf{(A1)}, fix $C \in \mathcal{C}$ and let $h \in \Uspace$ vanish whenever $\ell_C(\alpha) = 0$ (i.e., whenever $\alpha$ has exactly one mismatch on $J_C$). Re-center $h$ without changing its values as $h(\alpha) = \tilde{h}_0 + \sum_{k \in [X]} \tilde{u}_k(\alpha(k))$ with $\tilde{u}_j(c_{C,j}) = 0$ for $j \in J_C$ and $\tilde{u}_i(0) = 0$ for $i \notin J_C$. If $C = L_i$ has a free coordinate $i \notin J_C$, pick $j_0 = \operatorname{pred}(i) \in J_C$ and mismatch value $0 \ne 1 = c_{C, j_0}$; for every $a \in [A]$, the string $\alpha_a$ taking value $a$ at $i$, $0$ at $j_0$, and $c_{C,j}$ on $J_C \setminus \{j_0\}$ has exactly one mismatch, so $0 = h(\alpha_a) - h(\alpha_0) = \tilde{u}_i(a)$. Next, for any $j \in J_C$ and any $a \ne c_{C,j}$, the string matching $c_{C,j'}$ on $J_C \setminus \{j\}$, taking value $a$ at $j$, and taking $0$ on any free coordinate has exactly one mismatch, so $0 = h(\alpha) = \tilde{h}_0 + \tilde{u}_j(a)$, yielding $\tilde{u}_j(\alpha(j)) = -\tilde{h}_0\ind{\alpha(j) \ne c_{C,j}}$. Summing gives $h(\alpha) = \tilde{h}_0 - \tilde{h}_0 \sum_{j \in J_C} \ind{\alpha(j) \ne c_{C,j}} = -\tilde{h}_0 \ell_C(\alpha)$.

For \textbf{(A2)}, suppose $f(\alpha) := -\sum_{C \in \mathcal{C}} \lambda_C m_C(\alpha) = \sum_{C \in \mathcal{C}} \lambda_C \ind{\alpha \in C}$ belongs to $\Uspace$, written $f(\alpha) = f_0 + \sum_{k \in [X]} \phi_k(\alpha(k))$. For each coordinate $i \in [X]$ and any $a, a' \in [A]$, the two strings in $L_i$ with $i$-th coordinate $a$ and $a'$ lie in the same cell $L_i$, so $0 = f(\alpha_a) - f(\alpha_{a'}) = \phi_i(a) - \phi_i(a')$. Hence every $\phi_i$ is constant, so $f$ is constant on $\Omega$. Since every cell $C \in \mathcal{C}$ is nonempty, all $\lambda_C$ coincide.
\end{proof}

For any nonempty subset $S \subseteq [K]$, define the set of restricted saturating deterministic strategies
\begin{equation}\label{eq:WS}
  W_S := \bigl\{ (\alpha, \beta) \in \Omega \times [B]^S : \forall y \in S,\; \beta(y) \in M_y(\alpha) \bigr\}.
\end{equation}

\begin{theorem}[Full affine span on every deleted setting]\label{thm:full-span}
Suppose $\{\ell_y\}_{y \in [K]} \subset \Uspace$ satisfies \textbf{(A0)}--\textbf{(A2)}. For every $y_0 \in [K]$ with $S = [K] \setminus \{y_0\}$ (nonempty by Lemma~\ref{lem:K-ge-2}),
\[
  \spn_{\R}\bigl\{ (\Phi_S(\delta_v), 1) : v \in W_S \bigr\} = E_S \times \R.
\]
\end{theorem}
\begin{proof}
Since $E_S \times \R$ is a finite-dimensional real vector space, a linear subspace equals the whole space if and only if every linear functional $\varphi : E_S \times \R \to \R$ vanishing on its generators is identically zero. Let $\varphi$ be such a linear functional. Evaluating $\varphi$ on the canonical basis of $E_S \times \R$ yields real scalars $h_0$, $u_x(a)$ ($x \in [X], a \in [A]_+$, extended by $u_x(0) := 0$), $c_{y,b}$ ($y \in S, b \in [B]_+$), and $w_{x,y,a,b}$ ($x \in [X], y \in S, a \in [A]_+, b \in [B]_+$, extended by $w_{x,y,0,b} := 0$) such that for every $(p_A, p_B, p_{AB}, t) \in E_S \times \R$,
\begin{align*}
  \varphi(p_A, p_B, p_{AB}, t)
  &= h_0 t + \sum_{x \in [X],\, a \ne 0} u_x(a) p_A(x,a) + \sum_{y \in S,\, b \ne 0} c_{y,b} p_B(y,b) \\
  &\quad + \sum_{x \in [X],\, y \in S,\, a \ne 0,\, b \ne 0} w_{x,y,a,b} p_{AB}(x,y,a,b).
\end{align*}
On each deterministic generator $v = (\alpha, \beta) \in W_S$, this evaluates to
\begin{equation}\label{eq:phi-det}
  0 = \varphi(\Phi_S(\delta_{\alpha,\beta}), 1) = h(\alpha) + \sum_{y \in S} \sum_{b \in [B]_+} \ind{\beta(y) = b}\, h_{y,b}(\alpha),
\end{equation}
where $h(\alpha) := h_0 + \sum_x u_x(\alpha(x)) \in \Uspace$ and $h_{y,b}(\alpha) := c_{y,b} + \sum_x w_{x,y,\alpha(x),b} \in \Uspace$.

\emph{Step 1 (Ties).} Fix $y \in S$ and $b \in [B]_+$. For any $\alpha \in \Omega$ with $\ell_y(\alpha) = 0$, both $0$ and $b$ belong to $M_y(\alpha) = [B]$. Picking arbitrary minimizing responses $\beta(y') \in M_{y'}(\alpha)$ for $y' \in S \setminus \{y\}$ gives two elements $(\alpha, \beta_0), (\alpha, \beta_1) \in W_S$ differing only at $\beta_0(y) = 0$ and $\beta_1(y) = b$. Subtracting~\eqref{eq:phi-det} for these two strategies gives $h_{y,b}(\alpha) = 0$. By \textbf{(A1)}, there exists $\lambda_{y,b} \in \R$ with $h_{y,b} = \lambda_{y,b}\ell_y$.

\emph{Step 2 (Outcome independence for $B \ge 2$).} Fix $y \in S$. By \textbf{(A0)}, there exists $\alpha^* \in \Omega$ with $\ell_y(\alpha^*) < 0$, so $M_y(\alpha^*) = [B]_+$. For any $b, b' \in [B]_+$, comparing two strategies in $W_S$ at $\alpha^*$ differing only at $\beta(y) = b$ vs.\ $\beta(y) = b'$ yields $0 = h_{y,b}(\alpha^*) - h_{y,b'}(\alpha^*) = (\lambda_{y,b} - \lambda_{y,b'})\ell_y(\alpha^*)$, whence $\lambda_{y,b} = \lambda_{y,b'}$. Denote this common scalar by $\lambda_y$ ($y \in S$), and set $\lambda_{y_0} := 0$.

\emph{Step 3 (Global proportionality).} For every $\alpha \in \Omega$, define $\beta_\alpha : S \to [B]$ by $\beta_\alpha(y) := 1$ if $\ell_y(\alpha) < 0$ and $\beta_\alpha(y) := 0$ if $\ell_y(\alpha) \ge 0$. Then $(\alpha, \beta_\alpha) \in W_S$, and $\sum_{b \ne 0} \ind{\beta_\alpha(y)=b} h_{y,b}(\alpha) = \lambda_y m_y(\alpha)$ for every $y \in S$. Because $\lambda_{y_0} = 0$, equation~\eqref{eq:phi-det} becomes
\[
  h(\alpha) + \sum_{y \in [K]} \lambda_y m_y(\alpha) = 0 \qquad \forall \alpha \in \Omega.
\]
Hence $\sum_{y \in [K]} \lambda_y m_y = -h \in \Uspace$. By \textbf{(A2)}, all $\lambda_y$ are equal; since $\lambda_{y_0} = 0$, we obtain $\lambda_y = 0$ for all $y \in [K]$.

\emph{Step 4 (Vanishing of all coefficients).} It follows that $h_{y,b} \equiv 0$ for all $y \in S, b \in [B]_+$ and $h \equiv 0$ on $\Omega$. By uniqueness of normalized representations in $\Uspace$, $h_0 = 0$, $u_x(a) = 0$, $c_{y,b} = 0$, and $w_{x,y,a,b} = 0$ identically, so $\varphi \equiv 0$.
\end{proof}

\begin{corollary}[One-dimensional full-setting annihilator]\label{cor:full-facet}
Under the hypotheses of Theorem~\ref{thm:full-span}, the affine annihilator of $\{(\Phi_{[K]}(\delta_v), 1) : v \in W_{[K]}\}$ in the dual space $(E_{[K]} \times \R)^*$ is one-dimensional and spanned by the coordinate representation of $\Ft$; moreover, every Bob setting $y \in [K]$ carries a nonzero coefficient block in $\Ft$.
\end{corollary}
\begin{proof}
Repeat Steps~1--3 of Theorem~\ref{thm:full-span} with $S = [K]$ and without fixing $\lambda_{y_0} = 0$. Property~\textbf{(A2)} forces a single common scalar $\lambda \in \R$ with $\lambda_y = \lambda$ for all $y \in [K]$, whence $h_{y,b} = \lambda \ell_y$ for every $y \in [K], b \in [B]_+$ and $h = -\lambda \sum_{y \in [K]} m_y = \lambda g$, so $\varphi = \lambda \Ft$ in Collins--Gisin coordinates. Since $\ell_y \not\equiv 0$ for every $y \in [K]$ by~\textbf{(A0)}, every setting block is nonzero.
\end{proof}

\section{Universal Rational \texorpdfstring{$(3,4,5)$}{(3,4,5)} Two-Qubit CHSH Violation}\label{sec:chsh}

We next construct a single two-qubit quantum behavior $p_Q$ whose density matrix and POVM elements have exact rational entries (zero square roots) and which violates $\Ft(p_Q) = -1/5 < 0$ uniformly across all $X, A, B \ge 2$.

Let $v_\Phi := (1, 0, 0, 1)^T \in \C^2 \otimes \C^2$, and define the two-qubit Bell state $\rho_Q := \frac{1}{2} v_\Phi v_\Phi^\dagger$. Clearly $\rho_Q \succeq 0$ and $\Tr(\rho_Q) = 1$. On $\C^2$, define four projective binary POVMs as positive rational multiples of rank-one outer products:
\begin{align}\label{eq:rat-povms}
  P_{A_r} &:= \left(\begin{pmatrix}1\\0\end{pmatrix}\begin{pmatrix}1 & 0\end{pmatrix},\;
                     \begin{pmatrix}0\\1\end{pmatrix}\begin{pmatrix}0 & 1\end{pmatrix}\right), &
  P_{A_c} &:= \left(\frac{1}{2}\begin{pmatrix}1\\1\end{pmatrix}\begin{pmatrix}1 & 1\end{pmatrix},\;
                     \frac{1}{2}\begin{pmatrix}1\\-1\end{pmatrix}\begin{pmatrix}1 & -1\end{pmatrix}\right), \nonumber\\
  P_{B_1} &:= \left(\frac{1}{10}\begin{pmatrix}3\\-1\end{pmatrix}\begin{pmatrix}3 & -1\end{pmatrix},\;
                     \frac{1}{10}\begin{pmatrix}1\\3\end{pmatrix}\begin{pmatrix}1 & 3\end{pmatrix}\right), &
  P_{B_2} &:= \left(\frac{1}{5}\begin{pmatrix}1\\-2\end{pmatrix}\begin{pmatrix}1 & -2\end{pmatrix},\;
                     \frac{1}{5}\begin{pmatrix}2\\1\end{pmatrix}\begin{pmatrix}2 & 1\end{pmatrix}\right).
\end{align}
Each element is manifestly positive semidefinite, and direct addition gives $E_0 + E_1 = I_2$ for all four pairs. For real vectors $q_1, q_2 \in \R^2$ and scalars $c_1, c_2 \in \R$, the Born rule satisfies
\begin{align*}
  \Tr\!\left[\rho_Q\,(c_1 q_1 q_1^T \otimes c_2 q_2 q_2^T)\right] &= \frac{1}{2} c_1 c_2 (q_1^T q_2)^2, \\
  \Tr\!\left[\rho_Q\,(M \otimes I_2)\right] &= \frac{1}{2}\Tr(M), \qquad
  \Tr\!\left[\rho_Q\,(I_2 \otimes N)\right] = \frac{1}{2}\Tr(N).
\end{align*}
Using this formula on~\eqref{eq:rat-povms} yields the exact rational probabilities:
\begin{align}\label{eq:chsh-probs}
  p(r{=}1) &= p(c{=}1) = p(b_1{=}1) = p(b_2{=}1) = \frac{1}{2}, \nonumber\\
  p(r{=}1, b_1{=}1) &= \frac{9}{20}, \qquad
  p(c{=}1, b_1{=}1) = \frac{1}{10}, \qquad
  p(r{=}1, b_2{=}1) = \frac{1}{10}, \qquad
  p(c{=}1, b_2{=}1) = \frac{1}{20}.
\end{align}

\begin{proposition}[Universal rational CHSH embedding]\label{prop:chsh-embed}
For every $X, A, B \ge 2$, using the facet functional $\Ft$ of Proposition~\ref{prop:X2} ($X=2$) or Proposition~\ref{prop:X3} ($X \ge 3$), there exists a two-qubit quantum behavior $p_Q$ (with $d_A = d_B = 2$ and rational POVM entries) satisfying $\Ft(p_Q) = -1/5 < 0$.
\end{proposition}
\begin{proof}
Set $\rho = \rho_Q$, and set $M_{a|x} := 0$ for all $a \ge 2$ and $N_{b|y} := 0$ for all $b \ge 2$, so every event $b \ne 0$ reduces to $b = 1$. Write the marginal shorthands $p_A(a \ne 0 \mid x) := \sum_{a \ne 0} p_A(x,a)$ and $p_B(1 \mid y) := p_B(y, 1)$.

\emph{Case $X = 2$:} Assign Alice's settings $(M_{0|0}, M_{1|0}) := P_{A_r}$ and $(M_{0|1}, M_{1|1}) := P_{A_c}$. On Bob's settings $([A]_+ \times [A]_+) \sqcup \{*\}$:
\begin{itemize}
  \item $(1,1) \mapsto P_{B_1}$ and $* \mapsto P_{B_2}$;
  \item $(1, j)$ for $j \in \{2,\dots,A-1\}$ outputs $b=1$ deterministically ($N_{0|y}=0, N_{1|y}=I_2$);
  \item $(i, j)$ for $i \in \{2,\dots,A-1\}$ outputs $b=0$ deterministically ($N_{0|y}=I_2, N_{1|y}=0$).
\end{itemize}
Each setting $(1,j)$ ($j \ge 2$) contributes $-p(1, 1 \mid 0, (1,j)) + p(j, 1 \mid 1, (1,j)) = -p(r{=}1) + 0$; summing over all $A-2$ such settings gives $-(A-2)p(r{=}1)$, which cancels $+(A-2)p_A(a \ne 0 \mid 0) = +(A-2)p(r{=}1)$ identically (including $A=2$, where the sum is empty). Settings $(i,j)$ with $i \ge 2$ contribute $0$. Thus~\eqref{eq:F-tilde} reduces to
\begin{equation}\label{eq:chsh-red}
  \Ft(p_Q) = 1 - p(c{=}1) - p(r{=}1, b_1{=}1) + p(c{=}1, b_1{=}1) + p(r{=}1, b_2{=}1) + p(c{=}1, b_2{=}1) - p(b_2{=}1).
\end{equation}

\emph{Case $X \ge 3$:} Assign Alice's settings $(M_{0|0}, M_{1|0}) := P_{A_c}$, $(M_{0|1}, M_{1|1}) := P_{A_r}$, and for every $x \in \{2,\dots,X-1\}$ output $a = 0$ deterministically ($M_{0|x} = I_2, M_{a|x} = 0$ for $a \ge 1$). In Proposition~\ref{prop:X3}, $\alpha_{00} \in U_{\mathrm{sing}}$ and the three cells $L_1$, $L_2$ (valid since $X \ge 3$), and $C_0 := \{\alpha_{00}\} \in \mathcal{C}$ are pairwise distinct. Assign Bob's settings:
\begin{itemize}
  \item $L_1$: deterministic $b = 1$ ($N_{0|L_1} = 0, N_{1|L_1} = I_2$);
  \item $L_2 \mapsto P_{B_1}$ and $C_0 \mapsto P_{B_2}$;
  \item all other cells $C \notin \{L_1, L_2, C_0\}$: deterministic $b = 0$ ($N_{0|C} = I_2, N_{1|C} = 0$).
\end{itemize}
Since $\ind{\alpha(j) \ne c_{C,j}} = 1 - \ind{\alpha(j) = c_{C,j}}$, $p_Q$ is nonsignalling, and $N_{b|C} = 0$ for all $b \ge 2$, equation~\eqref{eq:F-tilde} with $g \equiv 1$ simplifies directly to $\Ft(p_Q) = 1 + \sum_{C \in \mathcal{C}} [(|J_C|-1)p_B(1\mid C) - \sum_{j \in J_C} p(c_{C,j}, 1 \mid j, C)]$. All cells outside $\{L_1, L_2, C_0\}$ contribute $0$. Recall that $|J_{L_1}| = |J_{L_2}| = X-1$ (with $c_{L_1,0}=1$ and $c_{L_2,1}=1$, all other fixed coordinates $0$) and $|J_{C_0}| = X$ (with $c_{C_0,j}=0$ for all $j$). Using $M_{0|x} = I_2$ for $x \ge 2$ and $p(0,1 \mid x, C) = p_B(1\mid C) - p(1,1 \mid x, C)$ for $x \in \{0,1\}$, the three active cells contribute:
\begin{align*}
  L_1:\quad & (X-2)\cdot 1 - \bigl[p(c{=}1) + (X-2)\cdot 1\bigr] = -p(c{=}1), \\
  L_2:\quad & (X-2)p(b_1{=}1) - \bigl[(p(b_1{=}1) - p(c{=}1, b_1{=}1))
    + p(r{=}1, b_1{=}1) + (X-3)p(b_1{=}1)\bigr] \\
    &= -p(r{=}1, b_1{=}1) + p(c{=}1, b_1{=}1), \\
  C_0:\quad & (X-1)p(b_2{=}1) - \bigl[(p(b_2{=}1) - p(c{=}1, b_2{=}1)) \\
    &\quad + (p(b_2{=}1) - p(r{=}1, b_2{=}1)) + (X-2)p(b_2{=}1)\bigr] \\
    &= -p(b_2{=}1) + p(r{=}1, b_2{=}1) + p(c{=}1, b_2{=}1).
\end{align*}
Summing $1$ with these three contributions reproduces~\eqref{eq:chsh-red} identically. Substituting~\eqref{eq:chsh-probs} into~\eqref{eq:chsh-red} gives
\[
  \Ft(p_Q) = 1 - \frac{1}{2} - \frac{9}{20} + \frac{1}{10} + \frac{1}{10} + \frac{1}{20} - \frac{1}{2} = -\frac{1}{5} < 0.\qedhere
\]
\end{proof}

\begin{remark}\label{rem:tsirelson}
Replacing $P_{B_1}, P_{B_2}$ with the optimal $\pi/4$ Tsirelson projectors $\frac{1}{2}(I_2 \pm (\sigma_z - \sigma_x)/\sqrt{2})$ and $\frac{1}{2}(I_2 \pm (-\sigma_z - \sigma_x)/\sqrt{2})$ strengthens the violation only slightly, from $-1/5 = -0.200$ to $(1-\sqrt{2})/2 \approx -0.2071$ (96.6\% efficiency), while the rational $(3,4,5)$ triple avoids all irrational numbers.
\end{remark}

\section{Direct-Sum Quantum Realization and Proof of Theorem~\texorpdfstring{\ref{thm:main}}{1}}\label{sec:main-proof}

We construct the relative-interior facet centroid $p^\circ$ and prove closure of finite-dimensional quantum behaviors under convex mixtures via direct sum.

\begin{lemma}[Diagonal quantum centroid $p^\circ$]\label{lem:pcirc}
For the family $\{\ell_y\}_{y \in [K]}$ of Proposition~\ref{prop:X2} or~\ref{prop:X3}, define the uniform minimizing response $R_y(b \mid \alpha) := \ind{b \in M_y(\alpha)} / |M_y(\alpha)|$ and the behavior
\[
  p^\circ(a, b \mid x, y) := \frac{1}{A^X} \sum_{\alpha \in \Omega} \ind{\alpha(x) = a}\, R_y(b \mid \alpha).
\]
Then:
\begin{enumerate}
  \item $p^\circ$ is finite-dimensional quantum with $d_A = d_B = A^X$;
  \item $\Ft(p^\circ) = 0$;
  \item for every nonempty $S \subseteq [K]$, the product weights $\mu_S(\alpha, \beta) := A^{-X} \prod_{y \in S} R_y(\beta(y) \mid \alpha)$ satisfy $\mu_S(v) > 0$ for all $v \in W_S$, $\mu_S(v) = 0$ for $v \notin W_S$, $\sum_{v \in W_S} \mu_S(v) = 1$, and $\pi_S(p^\circ) = \sum_{v \in W_S} \mu_S(v)\,\delta_v$.
\end{enumerate}
\end{lemma}
\begin{proof}
(1)~Index basis vectors of $\C^{A^X}$ by $\Omega = [A]^{[X]}$. Define the diagonal operators $\rho_0 := A^{-X} \sum_{\alpha \in \Omega} |\alpha,\alpha\rangle\langle\alpha,\alpha|$ on $\C^{A^X}\otimes\C^{A^X}$, together with $M^{(0)}_{a|x} := \sum_{\alpha : \alpha(x)=a} |\alpha\rangle\langle\alpha|$ and $N^{(0)}_{b|y} := \sum_{\alpha \in \Omega} R_y(b \mid \alpha)|\alpha\rangle\langle\alpha|$. All entries are nonnegative real diagonal entries, so $\rho_0, M^{(0)}_{a|x}, N^{(0)}_{b|y} \succeq 0$; clearly $\Tr(\rho_0)=1$, $\sum_a M^{(0)}_{a|x} = I_{A^X}$, $\sum_b N^{(0)}_{b|y} = I_{A^X}$ (since $\sum_b R_y(b \mid \alpha) = 1$), and $\Tr[\rho_0(M^{(0)}_{a|x} \otimes N^{(0)}_{b|y})] = p^\circ(a,b \mid x,y)$.

(3)~Since $M_y(\alpha)$ is nonempty, $R_y(b \mid \alpha) > 0 \iff b \in M_y(\alpha)$, so $\mu_S(\alpha, \beta) > 0 \iff (\alpha, \beta) \in W_S$. Factoring sums over $\beta : S \to [B]$ gives
\[
  \sum_{\beta \in [B]^S} \prod_{y' \in S} R_{y'}(\beta(y') \mid \alpha) = \prod_{y' \in S} \left(\sum_{b' \in [B]} R_{y'}(b' \mid \alpha)\right) = 1,
\]
whence $\sum_{v \in W_S} \mu_S(v) = A^{-X} \sum_\alpha 1 = 1$. Similarly, for fixed $x, a, b$ and $y \in S$,
\begin{align*}
  \sum_{\alpha, \beta} \mu_S(\alpha, \beta)\,\ind{\alpha(x)=a}\ind{\beta(y)=b}
  &= \frac{1}{A^X}\sum_{\alpha : \alpha(x)=a} R_y(b \mid \alpha) \prod_{y' \in S \setminus \{y\}} \left(\sum_{b'} R_{y'}(b' \mid \alpha)\right) \\
  &= p^\circ(a,b \mid x,y).
\end{align*}

(2)~Taking $S = [K]$ in (3) expresses $p^\circ$ as a convex combination of saturating deterministic vertices $\delta_v$ ($v \in W_{[K]}$), each having $\Ft(\delta_v) = 0$; by affinity, $\Ft(p^\circ) = 0$.
\end{proof}

\begin{lemma}[Direct-sum convex mixture]\label{lem:direct-sum}
If $p_1$ is finite-dimensional quantum in dimensions $(d_{A1}, d_{B1})$ and $p_2$ is finite-dimensional quantum in dimensions $(d_{A2}, d_{B2})$, then for every $\lambda \in [0, 1]$, the convex mixture $(1-\lambda)p_1 + \lambda p_2$ is finite-dimensional quantum in dimensions $(d_{A1}+d_{A2}, d_{B1}+d_{B2})$.
\end{lemma}
\begin{proof}
Let $(\rho_k, M^{(k)}, N^{(k)})$ realize $p_k$ on $\C^{d_{Ak}} \otimes \C^{d_{Bk}}$ ($k \in \{1, 2\}$). On $\C^{d_{A1}} \oplus \C^{d_{A2}}$ and $\C^{d_{B1}} \oplus \C^{d_{B2}}$, set block-diagonal POVMs $M_{a|x} := M^{(1)}_{a|x} \oplus M^{(2)}_{a|x}$ and $N_{b|y} := N^{(1)}_{b|y} \oplus N^{(2)}_{b|y}$, which are PSD and sum to $I_{d_{A1}+d_{A2}}$ and $I_{d_{B1}+d_{B2}}$ respectively. On $(\C^{d_{A1}} \oplus \C^{d_{A2}}) \otimes (\C^{d_{B1}} \oplus \C^{d_{B2}}) \cong (\C^{d_{A1}} \otimes \C^{d_{B1}}) \oplus (\C^{d_{A2}} \otimes \C^{d_{B2}}) \oplus (\C^{d_{A1}} \otimes \C^{d_{B2}}) \oplus (\C^{d_{A2}} \otimes \C^{d_{B1}})$, define
\[
  \rho := (1-\lambda)\rho_1 \oplus \lambda \rho_2 \oplus 0 \oplus 0.
\]
Since $1-\lambda \ge 0$, $\lambda \ge 0$, and $\rho_1, \rho_2 \succeq 0$, we have $\rho \succeq 0$ and $\Tr(\rho) = (1-\lambda)\Tr(\rho_1) + \lambda\Tr(\rho_2) = 1$. Finally,
\begin{align*}
  \Tr\!\left[\rho\,(M_{a|x} \otimes N_{b|y})\right]
  &= (1-\lambda)\Tr\!\left[\rho_1(M^{(1)}_{a|x} \otimes N^{(1)}_{b|y})\right]
   + \lambda\Tr\!\left[\rho_2(M^{(2)}_{a|x} \otimes N^{(2)}_{b|y})\right] \\
  &= (1-\lambda)p_1(a,b \mid x,y) + \lambda p_2(a,b \mid x,y).\qedhere
\end{align*}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix $X, A, B \ge 2$ and let $K = A^X - X(A-1) \ge 2$ (Lemma~\ref{lem:K-ge-2}). Choose the facet family $\{\ell_y\}_{y \in [K]}$ of Proposition~\ref{prop:X2} (when $X=2$) or Proposition~\ref{prop:X3} (when $X \ge 3$), the two-qubit rational CHSH behavior $p_Q$ of Proposition~\ref{prop:chsh-embed} (dimensions $d_A=d_B=2$, $\Ft(p_Q) = -1/5$), and the diagonal centroid $p^\circ$ of Lemma~\ref{lem:pcirc} (dimensions $d_A=d_B=A^X$, $\Ft(p^\circ) = 0$).

For each omitted setting $y_0 \in [K]$, put $S := [K] \setminus \{y_0\}$. By Theorem~\ref{thm:full-span}, the vector $(\Phi_S(\pi_S(p_Q)), 1) \in E_S \times \R$ lies in $\spn_\R\{(\Phi_S(\delta_v), 1) : v \in W_S\}$. Because every generator $(\Phi_S(\delta_v), 1)$ has entries in $\{0,1\}$ while $(\Phi_S(\pi_S(p_Q)), 1)$ has entries in $\Q$ (by~\eqref{eq:rat-povms} and Proposition~\ref{prop:chsh-embed}), fixing any total order on $W_S$ and greedily selecting the first $D_S + 1$ linearly independent columns of the augmented generator matrix and solving the resulting nonsingular linear system over $\Q$ by Gaussian elimination (extending $\gamma_S$ by $0$ on the remaining vertices of $W_S$) yields explicit rational coefficients $\gamma_S : W_S \to \Q$ satisfying
\[
  \sum_{v \in W_S} \gamma_S(v) = 1, \qquad
  \sum_{v \in W_S} \gamma_S(v)\,\Phi_S(\delta_v) = \Phi_S(\pi_S(p_Q)).
\]
Because $\mu_S(v) \in \Q_{>0}$ for every $v \in W_S$ (Lemma~\ref{lem:pcirc}(3)), the nonnegative rational quantity
\[
  C_S := \sum_{v \in W_S} \frac{|\gamma_S(v)|}{\mu_S(v)} \in \Q_{\ge 0}
\]
is well-defined. Set $\lambda_S := (1 + C_S)^{-1} \in (0, 1] \cap \Q$ and define the uniform rational mixing parameter
\[
  \lambda := \min_{y_0 \in [K]} \lambda_{[K] \setminus \{y_0\}} \in (0, 1] \cap \Q.
\]
Let $p := p_\lambda := (1-\lambda)p^\circ + \lambda p_Q$.
\begin{enumerate}
  \item \emph{Quantum realizability:} By Lemmas~\ref{lem:pcirc}(1) and~\ref{lem:direct-sum} and Proposition~\ref{prop:chsh-embed}, $p_\lambda$ is finite-dimensional quantum in dimensions $d_A = d_B = A^X + 2$.
  \item \emph{Nonlocality on $[K]$:} By affinity of $\Ft$, $\Ft(p_\lambda) = (1-\lambda)\Ft(p^\circ) + \lambda\Ft(p_Q) = -\lambda/5 < 0$. Since every local behavior on $[K]$ satisfies $\Ft(p) \ge 0$, $p_\lambda$ is nonlocal on $[K]$.
  \item \emph{Locality on every $S = [K] \setminus \{y_0\}$:} Define $w_S(v) := (1-\lambda)\mu_S(v) + \lambda\gamma_S(v)$ for $v \in W_S$ and $w_S(v) := 0$ for $v \notin W_S$. Since $\lambda \le \lambda_S = (1+C_S)^{-1}$, we have $\lambda C_S \le 1 - \lambda$; therefore for every $v \in W_S$,
  \[
    \lambda|\gamma_S(v)| = \lambda\,\mu_S(v)\frac{|\gamma_S(v)|}{\mu_S(v)} \le \lambda\,\mu_S(v) C_S \le (1-\lambda)\mu_S(v),
  \]
  which implies $w_S(v) \ge (1-\lambda)\mu_S(v) - \lambda|\gamma_S(v)| \ge 0$. Furthermore, $\sum_v w_S(v) = (1-\lambda)\sum_{v \in W_S}\mu_S(v) + \lambda\sum_{v \in W_S}\gamma_S(v) = 1$. Let $q_S := \sum_{v \in W_S} w_S(v)\,\delta_v$. Both $q_S$ and $\pi_S(p_\lambda)$ are normalized nonsignalling behaviors on $S$, and by linearity of $\Phi_S$,
  \begin{align*}
    \Phi_S(q_S) &= (1-\lambda)\sum_{v \in W_S}\mu_S(v)\Phi_S(\delta_v)
      + \lambda\sum_{v \in W_S}\gamma_S(v)\Phi_S(\delta_v) \\
    &= (1-\lambda)\Phi_S(\pi_S(p^\circ)) + \lambda\Phi_S(\pi_S(p_Q)) = \Phi_S(\pi_S(p_\lambda)).
  \end{align*}
  By Lemma~\ref{lem:coord-inj}, $q_S = \pi_S(p_\lambda)$ entrywise on $[X] \times S \times [A] \times [B]$, so $p_\lambda$ is local on $S$.\qedhere
\end{enumerate}
\end{proof}

\section{Exact Closed-Form Optimal Visibility and Local Hidden-Variable Models}\label{sec:optimal-vis}

The basis inversion in Section~\ref{sec:main-proof} gives a sufficient weight. To find the largest one along this particular segment we need two constructions. A local decomposition works up to the proposed endpoint. A Bell inequality fails just beyond it.

Denote the two non-deterministic Bob settings of $p_Q$ (Proposition~\ref{prop:chsh-embed}) by
\[
  (y_1, y_2) := \begin{cases} ((1,1),\; *) & \text{if } X = 2, \\ (L_2,\; C_0) & \text{if } X \ge 3, \end{cases}
\]
where $C_0 := \{\alpha_{00}\}$. Every other Bob setting $y \in [K] \setminus \{y_1, y_2\}$ deterministically outputs $b_Q(y) \in \{0,1\}$ in $p_Q$ (namely $b_Q((1,j)) = 1$ for $j \ge 2$ and $0$ otherwise when $X=2$; $b_Q(L_1) = 1$ and $0$ otherwise when $X \ge 3$). Denote Alice's two active CHSH settings by $(x_r, x_c) := (0, 1)$ for $X=2$ and $(1, 0)$ for $X \ge 3$.

\begin{theorem}[Exact closed-form optimal visibility along $(1-\lambda)p^\circ + \lambda p_Q$]\label{thm:opt-vis}
For all integers $X, A, B \ge 2$ and $K = A^X - X(A-1)$, the exact maximum visibility $\lambda^*(X,A,B) \in [0,1]$ such that $\pi_S(p_\lambda) \in \Lset_{X,S}^{A,B}$ for every deleted-setting subset $S = [K] \setminus \{y_0\}$ ($y_0 \in [K]$) is
\begin{equation}\label{eq:lambda-star}
  \lambda^*(X, A, B) = \begin{cases} 1 & \text{if } X = A = 2 \;\; (K = 2), \\[4pt] \dfrac{5}{5 + A^X B} & \text{otherwise } (K \ge 5). \end{cases}
\end{equation}
Specifically:
\begin{enumerate}
  \item \emph{(Sufficiency)} For every $\lambda \in (0, \lambda^*(X,A,B)]$, $p_\lambda$ satisfies $\Ft(p_\lambda) = -\lambda/5 < 0$ (reaching $-1/(5+A^X B)$ at $\lambda=\lambda^*$ for $K\ge5$, and $-1/5$ for $K=2$) and admits an explicit closed-form local hidden-variable decomposition on every $S = [K] \setminus \{y_0\}$.
  \item \emph{(Necessity)} Whenever $K \ge 5$ and $\lambda > 5/(5 + A^X B)$, there exist $y_0 \in [K]$ and an explicit integer-coefficient Bell functional $H \ge 0$ on $S = [K] \setminus \{y_0\}$ satisfying $H(p_\lambda) = (1-\lambda)/(A^X B) - \lambda/5 < 0$, so $\pi_S(p_\lambda) \notin \Lset_{X,S}^{A,B}$.
\end{enumerate}
\end{theorem}
\begin{proof}
By Lemma~\ref{lem:K-ge-2}, $K = 2$ iff $X=A=2$, and $K \ge 5$ otherwise.

\emph{Part 1 (Sufficiency).} Fix $y_0 \in [K]$ and $S := [K] \setminus \{y_0\}$.

\emph{Case 1: $y_0 \in \{y_1, y_2\}$.} On $S$, Bob has only one non-deterministic setting $y_* \in \{y_1, y_2\} \setminus \{y_0\}$, while every $y \in S \setminus \{y_*\}$ deterministically outputs $b_Q(y)$ and Alice deterministically outputs $a_x = 0$ for $x \ge 2$. For $b_* \in \{0,1\}$, define $\beta_{b_*} : S \to [B]$ by $\beta_{b_*}(y_*) = b_*$ and $\beta_{b_*}(y) = b_Q(y)$ for $y \ne y_*$. Because $p_Q(b_* \mid y_*) = 1/2 > 0$, the 8-vertex nonnegative distribution supported on $\alpha \in \{0,1\}^2 \times \{0\}^{X-2}$ and $b_* \in \{0,1\}$,
\[
  q_S(\alpha, \beta_{b_*}) := \frac{p_Q(\alpha(0), b_* \mid 0, y_*)\, p_Q(\alpha(1), b_* \mid 1, y_*)}{p_Q(b_* \mid y_*)} \ge 0,
\]
sums to $1$ and reproduces $\pi_S(p_Q)$ identically on all $(x,y,a,b)$ with $y \in S$. Thus $\pi_S(p_Q) \in \Lset_{X,S}^{A,B}$, and by convexity $\pi_S(p_\lambda) \in \Lset_{X,S}^{A,B}$ for all $\lambda \in [0, 1]$ (which already proves $\lambda^*(2,2,B) = 1$).

\emph{Case 2: $y_0 \notin \{y_1, y_2\}$ (hence $K \ge 5$).} Write $\beta_Q(b_1, b_2) : S \to [B]$ for the deterministic Bob strategy equal to $b_1$ at $y_1$, $b_2$ at $y_2$, and $b_Q(y)$ for all $y \in S \setminus \{y_1, y_2\}$, and write $\alpha(r, c) \in \{0,1\}^X$ for the Alice string with $\alpha(x_r) = r$, $\alpha(x_c) = c$, and $\alpha(x) = 0$ for $x \ge 2$.

\emph{Step 2a (Exact CHSH vertex reduction).} From~\eqref{eq:chsh-probs}, direct entrywise verification on the four active setting pairs yields the exact affine identity on $S$:
\[
  \pi_S(p_Q) = \frac{1}{10} d_1 + \frac{2}{5} d_2 + \frac{2}{5} d_3 + \frac{3}{10} d_4 - \frac{1}{10}\bigl(\delta_{v_+} + \delta_{v_-}\bigr),
\]
where $v_+ = (\alpha(0,0), \beta_Q(0,0))$, $v_- = (\alpha(1,1), \beta_Q(1,1))$, and
\begin{align*}
  d_1 &= \tfrac{1}{2}\bigl(\delta_{(\alpha(0,0), \beta_Q(1,1))} + \delta_{(\alpha(1,1), \beta_Q(0,0))}\bigr), &
  d_2 &= \tfrac{1}{2}\bigl(\delta_{(\alpha(0,0), \beta_Q(0,1))} + \delta_{(\alpha(1,1), \beta_Q(1,0))}\bigr), \\
  d_3 &= \tfrac{1}{2}\bigl(\delta_{(\alpha(1,0), \beta_Q(1,1))} + \delta_{(\alpha(0,1), \beta_Q(0,0))}\bigr), &
  d_4 &= \tfrac{1}{2}\bigl(\delta_{(\alpha(0,1), \beta_Q(0,1))} + \delta_{(\alpha(1,0), \beta_Q(1,0))}\bigr).
\end{align*}
Define the single-setting behavior difference on $S$, supported solely at $y_2$, by
\[
  \Delta(\alpha, y'; \tau) := \delta_{(\alpha, \mathbf{0})} - \delta_{(\alpha, \mathbf{0}^{y' \mapsto \tau})}
\]
for any $\alpha \in \Omega$, $y' \in S$, and $\tau \in [B]_+$ (where $\mathbf{0}$ is the all-zero strategy on $S$ and $\beta^{y' \mapsto \tau}$ modifies $\beta$ solely at $y'$ to $\tau$; note that at $y_2$, $\delta_{(\alpha_{00}, \beta_Q(0,0))} - \delta_{(\alpha_{00}, \beta_Q(0,1))} = \Delta(\alpha_{00}, y_2; 1)$ identically as behaviors on $S$). On Alice's coordinates, $\delta_{\alpha(1,1)} = \delta_{\alpha(1,0)} + \delta_{\alpha(0,1)} - \delta_{\alpha(0,0)}$ identically on $[X]$; tensoring with $(\delta_{b(y_2)=1} - \delta_{b(y_2)=0})$ at $y_2$ gives
\begin{align*}
  \delta_{v_+} &= \delta_{(\alpha(0,0), \beta_Q(0,1))} + \Delta(\alpha_{00}, y_2; 1), \\
  \delta_{v_-} &= \delta_{(\alpha(1,1), \beta_Q(1,0))} + \bigl(\delta_{(\alpha(1,0), \beta_Q(1,1))} - \delta_{(\alpha(1,0), \beta_Q(1,0))}\bigr) \\
  &\quad + \bigl(\delta_{(\alpha(0,1), \beta_Q(0,1))} - \delta_{(\alpha(0,1), \beta_Q(0,0))}\bigr) + \Delta(\alpha_{00}, y_2; 1).
\end{align*}
Substituting both identities cancels every negative term against $d_2, d_3, d_4$ and leaves
\begin{equation}\label{eq:pQ-Delta}
  \pi_S(p_Q) = p_{\mathrm{pos}} - \frac{1}{5}\,\Delta(\alpha_{00}, y_2; 1),
\end{equation}
where $p_{\mathrm{pos}}$ is the explicit convex combination of 8 deterministic vertices
\begin{align*}
  p_{\mathrm{pos}} &:= \frac{1}{20}\delta_{(\alpha(0,0), \beta_Q(1,1))} + \frac{1}{20}\delta_{(\alpha(1,1), \beta_Q(0,0))} + \frac{1}{10}\delta_{(\alpha(0,0), \beta_Q(0,1))} + \frac{1}{10}\delta_{(\alpha(1,1), \beta_Q(1,0))} \\
  &\quad + \frac{1}{10}\delta_{(\alpha(1,0), \beta_Q(1,1))} + \frac{3}{10}\delta_{(\alpha(0,1), \beta_Q(0,0))} + \frac{1}{20}\delta_{(\alpha(0,1), \beta_Q(0,1))} + \frac{1}{4}\delta_{(\alpha(1,0), \beta_Q(1,0))}.
\end{align*}

\emph{Step 2b (Closed-form vertex expansion of $\Delta(\alpha_{00}, y_2; 1)$ on $S$).} We expand $\Delta(\alpha_{00}, y_2; 1)$ as a signed sum of vertices in $W_S$ whose positive part (which becomes \emph{negative} in~\eqref{eq:pQ-Delta}) hits pairwise distinct Alice strings, each averaged uniformly over $[B]_+$.

\emph{Subcase $X = 2$ ($y_0 = (i_0, j_0) \in [A]_+^2 \setminus \{(1,1)\}$, $y_2 = *$):} For each $\sigma \in [B]_+$, define $\beta_\sigma : S \to [B]$ by $\beta_\sigma((i_0, j)) = \sigma$ for all $j \in [A]_+ \setminus \{j_0\}$ and $\beta_\sigma(y) = 0$ for all other $y \in S$. Because $\delta_{(0,0)} + \delta_{(i_0, j_0)} = \delta_{(i_0, 0)} + \delta_{(0, j_0)}$ on both Alice settings and all four vertices share $\beta_\sigma$,
\[
  \Delta(\alpha_{00}, *; 1) = \delta_{((0,0), \beta_\sigma)} - \delta_{((0,0), \beta_\sigma^{* \mapsto 1})}
  = \delta_{((i_0, 0), \beta_\sigma)} + \delta_{((0, j_0), \beta_\sigma)} - \delta_{((i_0, j_0), \beta_\sigma)} - \delta_{((0,0), \beta_\sigma^{* \mapsto 1})},
\]
with all four vertices in $W_S$. Averaging uniformly over $\sigma \in [B]_+$ leaves in $-\frac{1}{5}\Delta$ only two negative-weight families, on distinct Alice strings $(i_0, 0)$ and $(0, j_0)$, each with weight $-\frac{1}{5(B-1)}$ per $\sigma \in [B]_+$.

\emph{Subcase $X \ge 3$ ($y_0 = C_* \in \mathcal{C} \setminus \{L_2, C_0\}$, $y_2 = C_0$):} For $j \in [X]$ and $a \in [A]_+$, write $e_j(a) \in \Omega$ for the weight-1 string equal to $a$ at coordinate $j$ and $0$ elsewhere, $\tilde{e}_j := e_{\operatorname{pred}(j)}(1) \in L_j$, and $\hat{e}_j(a) := \tilde{e}_j + e_j(a) \in L_j$. For $\sigma \in [B]_+$, let $\beta^{(j)}_\sigma : S \to [B]$ equal $\sigma$ at $L_j$ and $0$ elsewhere. Since $\delta_{\hat{e}_j(a)} - \delta_{\tilde{e}_j} = \delta_{e_j(a)} - \delta_{\alpha_{00}}$ on all $x \in [X]$, tensoring with $\beta^{(j)}_\sigma$ (noting that $e_j(a)$ belongs to a unique cell $C_{j,a} \in \mathcal{C}$ distinct from $L_j$ since $X \ge 3$) yields the universal transfer identity for all $\sigma, \tau \in [B]_+$:
\begin{equation}\label{eq:transfer}
  \Delta(\alpha_{00}, C_0; 1) - \Delta(e_j(a), C_{j,a}; \tau)
  = \delta_{(\tilde{e}_j, \beta^{(j)}_\sigma)} + \delta_{(e_j(a), (\beta^{(j)}_\sigma)^{C_{j,a} \mapsto \tau})} - \delta_{(\hat{e}_j(a), \beta^{(j)}_\sigma)} - \delta_{(\alpha_{00}, (\beta^{(j)}_\sigma)^{C_0 \mapsto 1})}.
\end{equation}
We treat the three types of omitted cell $C_* \notin \{L_2, C_0\}$:
\begin{enumerate}
  \item \emph{$C_* = L_i$ ($i \in [X] \setminus \{2\}$):} Set $j = \operatorname{pred}(i)$ and $a = 1$, so $e_j(1) = \tilde{e}_i \in L_i = C_* \notin S$. Then $\Delta(\tilde{e}_i, L_i; \tau) \equiv 0$ on $S$, so~\eqref{eq:transfer} averaged over $\sigma \in [B]_+$ puts negative weight $-\frac{1}{5(B-1)}$ solely on $(\tilde{e}_j, \beta^{(j)}_\sigma)$ and $(\tilde{e}_i, \beta^{(j)}_\sigma)$ ($\tilde{e}_j \ne \tilde{e}_i$).
  \item \emph{$C_* = \{e_j(a)\}$ (weight-1 singleton, $a \ge 2$):} Again $C_{j,a} = C_* \notin S$, so $\Delta(e_j(a), C_*; \tau) \equiv 0$ on $S$, and~\eqref{eq:transfer} averaged over $\sigma \in [B]_+$ puts negative weight $-\frac{1}{5(B-1)}$ solely on $(\tilde{e}_j, \beta^{(j)}_\sigma)$ and $(e_j(a), \beta^{(j)}_\sigma)$.
  \item \emph{$C_* = \{\alpha^*\}$ (singleton with support $I := \{x : \alpha^*(x) \ne 0\}$, $k := |I| \ge 2$):} On all $X$ Alice coordinates, $(k-1)\delta_{\alpha_{00}} + \delta_{\alpha^*} = \sum_{x \in I} \delta_{e_x(\alpha^*(x))}$. Tensor with $\mathbf{0}$ on $S$ (noting $(\alpha^*, \mathbf{0}) \in W_S$ since $\alpha^* \in C_* \notin S$). Fix the proper 3-coloring $\kappa : [X] \to \{0,1,2\}$ of the $X$-cycle ($X \ge 3$) given by $\kappa(0)=0$, $\kappa(x)=1$ for odd $x \ge 1$, and $\kappa(x)=2$ for even $x \ge 2$ (satisfying $\kappa(x) \ne \kappa((x+1)\bmod X)$). For $(c_0, c_1, c_2) \in [B]_+^3$, set $\sigma_L(x) := c_{\kappa(x)}$, and $\sigma_C(x) := c_{\kappa((x+1)\bmod X)}$ if $\alpha^*(x) = 1$, or $\sigma_C(x) := c_{(\kappa(x)+1)\bmod 3}$ if $\alpha^*(x) \ge 2$. Subtracting the tensored identity from the sum of~\eqref{eq:transfer} over $x \in I$ with $(\sigma, \tau) = (\sigma_L(x), \sigma_C(x))$ yields coefficient $k - (k-1) = 1$ on $\Delta(\alpha_{00}, C_0; 1)$. At $\alpha_{00}$, the telescoping identity
  \[
    (k-1)\delta_{(\alpha_{00}, \mathbf{0}^{C_0 \mapsto 1})} - \sum_{x \in I} \delta_{(\alpha_{00}, (\beta^{(x)}_{\sigma_L(x)})^{C_0 \mapsto 1})} = -\delta_{(\alpha_{00}, \beta^{(I)})},
  \]
  where $\beta^{(I)}(L_x) = \sigma_L(x)$ ($x \in I$), $\beta^{(I)}(C_0) = 1$, and $\beta^{(I)}(C) = 0$ elsewhere, turns all $\alpha_{00}$ terms positive in $\pi_S(p_Q)$. Whenever $x' := \operatorname{pred}(x) \in I$ and $\alpha^*(x') = 1$, we have $\tilde{e}_x = e_{x'}(1)$, $C_{x',1} = L_x$, and $\sigma_C(x') = \sigma_L(x)$, so $+\delta_{(\tilde{e}_x, \beta^{(x)}_{\sigma_L(x)})}$ and $-\delta_{(e_{x'}(1), \mathbf{0}^{C_{x',1} \mapsto \sigma_C(x')})}$ cancel pointwise. Averaging uniformly over $(c_0, c_1, c_2) \in [B]_+^3$, the surviving negative-weight vertices of $\pi_S(p_Q)$ have pairwise distinct Alice strings: $(\alpha^*, \mathbf{0})$ with weight $-1/5$; each $(e_x(\alpha^*(x)), (\beta^{(x)}_{\sigma_L})^{C_{x,\alpha^*(x)} \mapsto \sigma_C})$ ($x \in I$) with weight $-\frac{1}{5(B-1)^2}$ over $(\sigma_L, \sigma_C) \in [B]_+^2$ (as $\sigma_L(x)$ and $\sigma_C(x)$ draw from distinct colors); and each uncancelled $(\tilde{e}_x, \beta^{(x)}_{\sigma_L})$ with weight $-\frac{1}{5(B-1)}$ over $\sigma_L \in [B]_+$.
\end{enumerate}

\emph{Step 2c (Comonotonic coupling $\nu_S$ of $\pi_S(p^\circ)$).} Because $\pi_S(p^\circ)(a,b \mid x,y) = A^{-X}\sum_\alpha \ind{\alpha(x)=a} R_y(b \mid \alpha)$ depends only on the single-setting marginals $R_y(\cdot \mid \alpha)$, we couple Bob's outcomes separately for each $\alpha \in \Omega$:
\begin{itemize}
  \item If the negative-weight family at $\alpha$ sets $\beta(y) = 0$ on all tie settings ($M_y(\alpha) = [B]$) and $\beta(y) = \sigma \in [B]_+$ on all strict-negative settings ($M_y(\alpha) = [B]_+$)—namely $(i_0, 0)$ for $X=2$, and $\alpha^*, \tilde{e}_j$ for $X \ge 3$—draw independent $U \sim \operatorname{Unif}([B])$ and $V_1 \sim \operatorname{Unif}([B]_+)$ and set $\beta(y) = 0$ if $M_y = \{0\}$, $\beta(y) = V_1$ if $M_y = [B]_+$, and $\beta(y) = U$ if $M_y = [B]$. At $U = 0$, every negative-weight vertex receives weight $\nu_S = \frac{1}{A^X B (B-1)^r}$ ($r = 0$ for $\alpha^*$, $r = 1$ otherwise).
  \item If the negative-weight family at $\alpha$ sets a nonempty tie subset $T_\alpha \subseteq \{y \in S : M_y(\alpha) = [B]\}$ to $\sigma_2 \in [B]_+$ while all other tie settings output $0$—namely $(0,j_0)$ with $T = \{(i_0, j) : j \ne j_0\}$ for $X=2$, $\tilde{e}_i$ or weight-1 $\alpha^*$ with $T = \{L_j\}$, and $e_x(\alpha^*(x))$ with $T = \{L_x\}$ for $X \ge 3$—draw mutually independent $U \sim \operatorname{Unif}([B])$ and $V_1, V_2 \sim \operatorname{Unif}([B]_+)$ and set $\beta(y) = 0$ if $M_y = \{0\}$, $\beta(y) = V_1$ if $M_y = [B]_+$, $\beta(y) = (U + V_2) \bmod B$ if $y \in T_\alpha$, and $\beta(y) = U$ if $M_y = [B]$ and $y \notin T_\alpha$. Because $(U + V_2) \bmod B$ is exact uniform on $[B]$, every marginal equals $R_y(\cdot \mid \alpha)$ identically, and at $U = 0$ every negative-weight vertex receives weight $\nu_S = \frac{1}{A^X B (B-1)^r}$ ($r = 1$ if no $[B]_+$ setting is varied, $r = 2$ for $e_x(\alpha^*(x))$).
\end{itemize}
In every case, the worst-case ratio across all negative-weight vertices $v$ is identically
\[
  \frac{|\gamma_S(v)|}{\nu_S(v)} = \frac{1/(5(B-1)^r)}{1/(A^X B(B-1)^r)} = \frac{A^X B}{5}.
\]
Thus $w_S(v) := (1-\lambda)\nu_S(v) + \lambda\gamma_S(v) \ge 0$ for all $v$ whenever $(1-\lambda)/\lambda \ge A^X B / 5$, i.e., $\lambda \le \frac{5}{5 + A^X B}$, giving an explicit local hidden-variable model for $\pi_S(p_\lambda)$ on every $S = [K] \setminus \{y_0\}$.

\emph{Part 2 (Necessity for $K \ge 5$).} We construct one $y_0 \in [K]$ and an integer-coefficient Bell functional $H(\delta_{\alpha,\beta}) = h(\alpha) + \sum_{y \in S} \ind{\beta(y) \ne 0}\,\ell'_y(\alpha)$ on $S = [K] \setminus \{y_0\}$ ($h, \ell'_y \in \Uspace$) satisfying $H(\delta_{\alpha,\beta}) \ge 0$ for all $(\alpha, \beta)$, $H(p_Q) = -1/5$, and $H(p^\circ) = 1/(A^X B)$:
\begin{itemize}
  \item \emph{Case $X = 2, A \ge 3$:} Omit $y_0 = (2,2)$ and merge $a_1 = 2$ into $a_1 = 0$. Define $c'(\alpha) := \ind{\alpha_1 \notin \{0, 2\}}$, $h(\alpha) := 1 + (A-3)r(\alpha) - c'(\alpha)$, $\ell'_*(\alpha) := r(\alpha) + c'(\alpha) - 1$, $\ell'_{(i,2)} \equiv 0$ for all $i \in [A]_+$, and $\ell'_{(i,j)} := \ell_{(i,j)}$ for all $j \ne 2$. Then $H$ is the outcome-merged ZCG functional for $A$ rows and $A-1$ columns, so $\min_\beta H(\delta_{\alpha,\beta}) = 0$ for all $\alpha \in [A]^2$. In $p_Q$, Alice never outputs $a_1 = 2$ and the $A-3$ retained settings $(1,j)$ ($j \ge 3$) output $b=1$ deterministically (cancelling $+(A-3)r$), giving $H(p_Q) = \Ft(p_Q) = -1/5$. On $p^\circ$, every $\alpha \ne (0,2)$ contributes $0$, while at $\alpha = (0,2)$ we have $h(0,2) = 1$, $\ell'_*(0,2) = -1$, and $R_*(b \ne 0 \mid (0,2)) = (B-1)/B$ (since $\ell_*(0,2) = 0$), yielding $H(p^\circ) = A^{-2}(1 - \frac{B-1}{B}) = \frac{1}{A^2 B}$.
  \item \emph{Case $X \ge 3, A \ge 2$:} Omit $y_0 = L_0$, put $\Omega_0 := \{\alpha \in \Omega : \alpha(0) = 0\}$, and set $h(\alpha) := \ind{\alpha(0) = 0} = 1 - \ind{\alpha(0) \ne 0} \in \Uspace$. Notice $\Omega_0 \cap L_0 = \{\alpha^\dagger\}$ consists of the single point $\alpha^\dagger := (0,\dots,0,1)$. Choose the adjacent cell $C' \in S$ contained in $\Omega_0$ and its modified functional $\ell'_{C'} \in \Uspace$ by:
  \begin{itemize}
    \item $X = 3, A = 2$: $C' = C_0$, $\ell'_{C'}(\alpha) := \ind{\alpha_0 \ne 0} + \ind{\alpha_1 \ne 0} - 1$;
    \item $X = 3, A \ge 3$: $C' = \{(0,2,1)\} \in U_{\mathrm{sing}}$, $\ell'_{C'}(\alpha) := \ind{\alpha_0 \ne 0} + \ind{\alpha_1 \notin \{0,2\}} + \ind{\alpha_2 \ne 1} - 1$;
    \item $X \ge 4, A \ge 2$: $C' = \{(0,1,0,\dots,0,1)\} \in U_{\mathrm{sing}}$, $\ell'_{C'}(\alpha) := \ind{\alpha_0 \ne 0} + \ind{\alpha_1 \notin \{0,1\}} + \sum_{j=2}^{X-2}\ind{\alpha_j \ne 0} + \ind{\alpha_{X-1} \ne 1} - 1$.
  \end{itemize}
  Set $\ell'_C := \ell_C$ for every other cell $C \in S$ contained in $\Omega_0$, and $\ell'_C := 0$ for all cells $C \not\subseteq \Omega_0$ (including $L_1$). Outside $\Omega_0$, $h(\alpha) = 0$ and every active $\ell'_C(\alpha) \ge 0$; inside $\Omega_0$, the sets $\{\ell'_C = -1\}$ (with $C'$ enlarged to $C' \cup \{\alpha^\dagger\}$) partition $\Omega_0$, so $\min_\beta H(\delta_{\alpha,\beta}) = 0$ everywhere. On $p_Q$, $h(p_Q) = 1 - p(c{=}1)$, $L_2$ and $C_0$ remain active (with $\ell'_{C_0} = \ell_{C_0}$ on the support of $p_Q$ at $X=3, A=2$), and all other active cells output $b=0$ deterministically, so $H(p_Q) = -1/5$. Because $\ell'_{C'} \le \ell_{C'}$ everywhere and $\alpha^\dagger$ has Hamming distance $1$ from $C'$, on $p^\circ$ every $\alpha \ne \alpha^\dagger$ contributes $0$ while $\alpha^\dagger$ contributes $1 - R_{C'}(b \ne 0 \mid \alpha^\dagger) = 1/B$, giving $H(p^\circ) = \frac{1}{A^X B}$.
\end{itemize}
Hence for any $\lambda > \frac{5}{5+A^X B}$, $H(p_\lambda) = \frac{1-\lambda}{A^X B} - \frac{\lambda}{5} < 0$, proving $\pi_S(p_\lambda) \notin \Lset_{X,S}^{A,B}$.
\end{proof}

\begin{theorem}[$B$-independent exact optimal visibility via binary-balanced centroid]\label{thm:B-indep}
Define the binary-balanced minimizing response distribution on $\mathcal{T}$:
\[
  \widetilde{R}_y(b \mid \alpha) := \begin{cases}
    1 & \text{if } \ell_y(\alpha) > 0,\; b = 0, \\
    \frac{1}{B-1} & \text{if } \ell_y(\alpha) < 0,\; b \in [B]_+, \\
    \frac{1}{2} & \text{if } \ell_y(\alpha) = 0,\; b = 0, \\
    \frac{1}{2(B-1)} & \text{if } \ell_y(\alpha) = 0,\; b \in [B]_+,
  \end{cases}
\]
and set $\tilde{p}^\circ(a,b \mid x,y) := A^{-X}\sum_{\alpha \in \Omega} \ind{\alpha(x)=a}\,\widetilde{R}_y(b \mid \alpha)$. Then $\tilde{p}^\circ \in \relint(\mathcal{T})$ is realized on $\C^{A^X}\otimes\C^{A^X}$, and the exact optimal visibility along $(1-\lambda)\tilde{p}^\circ + \lambda p_Q$ is independent of $B \ge 2$:
\begin{equation}\label{eq:lambda-tilde-star}
  \tilde{\lambda}^*(X, A, B) = \begin{cases} 1 & \text{if } X = A = 2, \\[4pt] \dfrac{5}{5 + 2A^X} & \text{otherwise } (K \ge 5). \end{cases}
\end{equation}
\end{theorem}
\begin{proof}
Replace the uniform variable $U \sim \operatorname{Unif}([B])$ in Step~2c of Theorem~\ref{thm:opt-vis} by a fair coin $U \sim \operatorname{Unif}(\{0,1\})$: set $\beta(y) = 0$ if $U=0$ and $\beta(y) = V_1 \in [B]_+$ if $U=1$ on unshifted tie settings, and $\beta(y) = V_2 \in [B]_+$ if $U=0$ and $\beta(y) = 0$ if $U=1$ on shifted tie settings $y \in T_\alpha$. Every marginal equals $\widetilde{R}_y(\cdot \mid \alpha)$ identically, and at $U=0$ every negative-weight vertex receives weight $\tilde{\nu}_S = \frac{1}{2A^X(B-1)^r}$, giving ratio $|\gamma_S|/\tilde{\nu}_S = 2A^X/5$ and sufficiency for $\lambda \le \frac{5}{5+2A^X}$. Conversely, the exact same dual Bell functional $H$ of Theorem~\ref{thm:opt-vis} satisfies $H(\tilde{p}^\circ) = A^{-X}(1 - \frac{1}{2}) = \frac{1}{2A^X}$ and $H(p_Q) = -1/5$, proving exact necessity.
\end{proof}

\section{Hilbert-Space Dimension Reduction and Low-Dimensional Realizations}\label{sec:dim-reduction}

We now show how to sharply reduce the local Hilbert-space dimension below $d = A^X + 2$, upgrade all direct-sum mixed realizations to \emph{single pure states} of the same dimension, and establish exact minimal-dimension realizations for small scenarios.

\begin{lemma}[HJW purification and asymmetric dimension collapse]\label{lem:hjw}
Every finite-dimensional quantum behavior $p$ realized on $\C^{d_A} \otimes \C^{d_B}$ (mixed state $\rho$, general POVMs $M_{a|x}, N_{b|y}$) is identically realized by a single pure state $|\Psi\rangle \in \C^r \otimes \C^r$ of full Schmidt rank $r \le \min(d_A, d_B)$ (with general POVMs).
\end{lemma}
\begin{proof}
Without loss of generality assume $d_A \le d_B$. Define the steered operators $\sigma_{b|y} := \Tr_B[\rho(I_{d_A} \otimes N_{b|y})] \succeq 0$ and $\rho_A := \Tr_B(\rho) = \sum_b \sigma_{b|y} \succeq 0$ on $\C^{d_A}$. Put $r := \operatorname{rank}(\rho_A) \le d_A$ and restrict to $\supp(\rho_A) \cong \C^r$ (which contains $\supp(\sigma_{b|y})$ since $0 \preceq \sigma_{b|y} \preceq \rho_A$). Writing the spectral decomposition $\rho_A = \sum_{i=1}^r \mu_i |e_i\rangle\langle e_i|$ ($\mu_i > 0$) and picking an orthonormal basis $\{|f_i\rangle\}_{i=1}^r$ of $\C^r$, define the unit pure state $|\Psi\rangle := \sum_{i=1}^r \sqrt{\mu_i}\,|e_i\rangle \otimes |f_i\rangle$, restrict $M'_{a|x} := \Pi_r M_{a|x} \Pi_r$, and define Bob's POVM elements on $\C^r$ by $\langle f_i | N'_{b|y} | f_j \rangle := \langle e_j | \rho_A^{-1/2} \sigma_{b|y} \rho_A^{-1/2} | e_i \rangle$. Since transposition preserves positive semidefiniteness, $N'_{b|y} \succeq 0$, $\sum_b N'_{b|y} = I_r$, and $\langle \Psi | (M'_{a|x} \otimes N'_{b|y}) | \Psi \rangle = \sum_{i,j} \langle e_i | M'_{a|x} | e_j \rangle \langle e_j | \sigma_{b|y} | e_i \rangle = \Tr(M'_{a|x}\sigma_{b|y}) = p(a,b \mid x,y)$.
\end{proof}

\begin{theorem}[Reduced-support pure-state dimension bound]\label{thm:dim-red}
For all integers $X, A, B \ge 2$ and $K = A^X - X(A-1)$, quantum sharpness on $[K]$ is realized by a single full-Schmidt-rank pure state $|\Psi_\lambda\rangle \in \C^d \otimes \C^d$ (with projective Alice measurements and block-diagonal Bob POVMs) with $B$-independent dimension $d$ and visibility $\lambda$:
\begin{enumerate}
  \item $X = 2, A = 2, B \ge 2$ ($K = 2$): $d = 2$, $\lambda = 1$, $\Ft = -1/5$;
  \item $X = 2, A \ge 3, B \ge 2$ ($K = (A-1)^2 + 1$): $d = 2A = O(\sqrt{K})$, $\lambda = \dfrac{5}{4A + 1}$, $\Ft = -\dfrac{1}{4A + 1}$;
  \item $X \ge 3, A \ge 2, B \ge 2$ ($K = A^X - X(A-1)$): $d = K + 1$, $\lambda = \dfrac{5}{2K + 3}$, $\Ft = -\dfrac{1}{2K + 3}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Case~(1) is realized directly by $p_Q$ (Proposition~\ref{prop:chsh-embed}). For $K \ge 5$, inspect Step~2b of Theorem~\ref{thm:opt-vis}: across all $y_0 \in [K]$, negative weights in $\gamma_S$ occur exclusively on the reduced Alice support subset $\Omega_{\mathrm{red}} \subset \Omega$ defined by
\[
  \Omega_{\mathrm{red}}^{(2)} := \{(i,0) : i \in [A]_+\} \cup \{(0,j) : j \in [A]_+\} \quad (X=2,\; |\Omega_{\mathrm{red}}^{(2)}| = 2A - 2),
\]
and
\[
  \Omega_{\mathrm{red}}^{(X)} := \{\tilde{e}_i : i \in [X]\} \cup (U_{\mathrm{sing}} \setminus \{\alpha_{00}\}) \quad (X \ge 3,\; |\Omega_{\mathrm{red}}^{(X)}| = X + (A^X - XA - 1) = K - 1),
\]
noting that for $X \ge 3$ every weight-1 string $e_x(a)$ either equals $\tilde{e}_{(x+1)\bmod X}$ (if $a = 1$) or belongs to $U_{\mathrm{sing}} \setminus \{\alpha_{00}\}$ (if $a \ge 2$). Define $p_{\mathrm{red}}(a,b \mid x,y) := |\Omega_{\mathrm{red}}|^{-1}\sum_{\alpha \in \Omega_{\mathrm{red}}} \ind{\alpha(x)=a}\,\widetilde{R}_y(b \mid \alpha)$ (which satisfies $\Ft(p_{\mathrm{red}}) = 0$) and $p_\lambda := (1-\lambda)p_{\mathrm{red}} + \lambda p_Q$. Applying the binary-balanced coupling of Theorem~\ref{thm:B-indep} restricted to $\Omega_{\mathrm{red}}$ gives $\tilde{\nu}_S = \frac{1}{2|\Omega_{\mathrm{red}}|(B-1)^r}$ on every negative-weight vertex, so $\pi_S(p_\lambda) \in \Lset_{X,S}^{A,B}$ for every $y_0 \in [K]$ whenever $\lambda \le \frac{5}{5 + 2|\Omega_{\mathrm{red}}|}$, yielding $\lambda = \frac{5}{4A+1}$ ($X=2$) and $\lambda = \frac{5}{2K+3}$ ($X \ge 3$).

Finally, put $d := |\Omega_{\mathrm{red}}| + 2$ ($d = 2A$ for $X=2$; $d = K+1$ for $X \ge 3$) and define the full-Schmidt-rank unit pure state on $\C^d \otimes \C^d$:
\[
  |\Psi_\lambda\rangle := \sqrt{\frac{1-\lambda}{|\Omega_{\mathrm{red}}|}} \sum_{\alpha \in \Omega_{\mathrm{red}}} |\alpha\rangle \otimes |\alpha\rangle
  + \sqrt{\frac{\lambda}{2}}\bigl(|d-2, d-2\rangle + |d-1, d-1\rangle\bigr),
\]
together with block-diagonal measurements $M_{a|x} = (\sum_{\alpha \in \Omega_{\mathrm{red}} : \alpha(x)=a} |\alpha\rangle\langle\alpha|) \oplus M^Q_{a|x}$ and $N_{b|y} = (\sum_{\alpha \in \Omega_{\mathrm{red}}} \widetilde{R}_y(b\mid\alpha)|\alpha\rangle\langle\alpha|) \oplus N^Q_{b|y}$. Because the classical block operators are diagonal in $\{|\alpha\rangle\}$ and block-diagonal across $\C^{|\Omega_{\mathrm{red}}|} \oplus \C^2$, all cross terms vanish and $\langle \Psi_\lambda | (M_{a|x} \otimes N_{b|y}) | \Psi_\lambda \rangle = p_\lambda(a,b \mid x,y)$ identically.
\end{proof}

\begin{proposition}[Near-tightness within diagonal mixtures for $X \ge 3$]\label{prop:diag-tight}
For $X \ge 3$ and $A, B \ge 2$, let $q = \sum_{v = (\alpha,\beta) \in W_{[K]}} \mu(v)\delta_v \in \mathcal{T}$ be any facet behavior, with Alice-marginal weights $\mu(\alpha) := \sum_{\beta : (\alpha,\beta) \in W_{[K]}} \mu(\alpha,\beta)$. If any singleton cell $C_* = \{\alpha^*\} \in U_{\mathrm{sing}} \setminus \{C_0\}$ or any line $L_i$ ($i \notin \{1,2\}$) carries total weight $\sum_{\alpha \in C_*} \mu(\alpha) = 0$, then $(1-\lambda)q + \lambda p_Q$ is nonlocal on $S = \mathcal{C} \setminus \{C_*\}$ for every $\lambda > 0$. Consequently, any diagonal mixture with $p_Q$ for $X \ge 3$ requires support on at least $K - 3$ cells, so $|\Omega_{\mathrm{red}}^{(X)}| = K - 1$ is tight up to at most $2$ strings within this ansatz.
\end{proposition}
\begin{proof}
Consider the truncated Bell functional $\Ft_S(\delta_{\alpha,\beta}) := 1 + \sum_{C \in S} \ind{\beta(C) \ne 0}\ell_C(\alpha) \ge 0$ on $S = \mathcal{C} \setminus \{C_*\}$. For every $(\alpha, \beta) \in W_{[K]}$, $\Ft_S(\delta_{\alpha,\beta}) = \ind{\alpha \in C_*}$, so $\Ft_S(q) = \sum_{\alpha \in C_*} \mu(\alpha) = 0$. Meanwhile, since $b_Q(C_*) = 0$ deterministically for $C_* \notin \{L_1, L_2, C_0\}$, we have $\Ft_S(p_Q) = \Ft(p_Q) = -1/5 < 0$. Hence $\Ft_S((1-\lambda)q + \lambda p_Q) = -\lambda/5 < 0$ for all $\lambda > 0$, proving nonlocality on $S$.
\end{proof}

Moving outside the direct-sum ansatz yields strictly smaller local dimensions, which we certify with zero floating-point error over exact $\Q$. Define the rational stereographic unit-vector maps $\vec{n}_\pm(u, w) := \bigl(\frac{2u}{1+u^2+w^2}, \frac{2w}{1+u^2+w^2}, \pm\frac{1-u^2-w^2}{1+u^2+w^2}\bigr) \in S^2 \cap \Q^3$.

\begin{theorem}[Small witnesses for $(3,2,2)$ and $(2,3,2)$]\label{thm:small-dim}
Let $d_{\min}(X,A,B)$ denote the minimum local Hilbert-space dimension $d_A = d_B = d$ admitting a quantum sharp behavior on $[K]$. Then:
\begin{enumerate}
  \item \emph{Exact minimum $d_{\min}(3,2,2) = 2$:} For $(X,A,B) = (3,2,2)$ ($K=5$), sharpness is realized on $\C^2 \otimes \C^2$ by the Pythagorean pure two-qubit state ($220^2 + 459^2 = 509^2$)
  \[
    |\Psi\rangle = -\frac{220}{509}|00\rangle - \frac{459}{509}|11\rangle
  \]
  and rank-1 projective measurements $M_{a|x} = \frac{1}{2}(I_2 + (-1)^a \vec{a}_x \cdot \vec{\sigma})$ and $N_{b|y} = \frac{1}{2}(I_2 + (-1)^b \vec{b}_y \cdot \vec{\sigma})$ (Bob ordered $L_0, L_1, L_2, C_0, C_1$) with exact rational Bloch vectors
  \begin{align*}
    \vec{a}_0 &= \vec{n}_+\!\bigl(\tfrac{5}{19},\tfrac{3}{14}\bigr), &
    \vec{a}_1 &= \vec{n}_+\!\bigl(-\tfrac{1}{20},\tfrac{6}{13}\bigr), &
    \vec{a}_2 &= \vec{n}_+\!\bigl(\tfrac{6}{11},\tfrac{9}{17}\bigr), \\
    \vec{b}_0 &= \vec{n}_+\!\bigl(\tfrac{7}{4},-\tfrac{3}{19}\bigr), &
    \vec{b}_1 &= \vec{n}_+\!\bigl(-\tfrac{2}{15},\tfrac{3}{14}\bigr), &
    \vec{b}_2 &= \vec{n}_+\!\bigl(-\tfrac{4}{11},-\tfrac{18}{19}\bigr), \\
    \vec{b}_3 &= \vec{n}_-\!\bigl(-\tfrac{1}{6},\tfrac{1}{15}\bigr), &
    \vec{b}_4 &= \vec{n}_+\!\bigl(\tfrac{4}{7},-\tfrac{3}{5}\bigr).
  \end{align*}
  This realization yields the exact rational ZCG Bell violation
  \[
    \Ft(p) = -\frac{656014483998846183784752711756084721027}{17466061480310734447441747793236781701420} \approx -0.037559 < 0,
  \]
  admits strictly positive exact-$\Q$ local decompositions on all five 4-setting subsets, and is algebraically irreducible ($\vec{a}_0 \times \vec{a}_1 \ne 0$, $\vec{b}_0 \times \vec{b}_1 \ne 0$, so $\Alg^*\{M_{a|x}\} = \Alg^*\{N_{b|y}\} = M_2(\C)$). Since $d=1$ is strictly local, $d_{\min}(3,2,2) = 2$.
  \item \emph{Exact upper bound $d_{\min}(2,3,2) \le 3$:} For $(X,A,B) = (2,3,2)$ ($K=5$), sharpness is realized on $\C^3 \otimes \C^3$ by the purely real full-Schmidt-rank pure two-qutrit state $|\Psi\rangle = \|\Psi\|_F^{-1}\sum_{i,j=0}^2 \Psi_{ij}|i,j\rangle$ with
  \[
    \Psi = \begin{pmatrix} -1/4 & -3/8 & 3/8 \\ 2/7 & 3/8 & 0 \\ 3/5 & -1/5 & -1/8 \end{pmatrix}, \qquad \det(\Psi) = -\frac{963}{8960} \ne 0,
  \]
  Alice's rank-1 real projectors $M_{a|x} = |u_{x,a}\rangle\langle u_{x,a}|$ given by the columns of the rational Cayley rotations $U_x = (I_3 - S_x)(I_3 + S_x)^{-1} \in SO(3,\Q)$ for skew-symmetric $S_x$ with upper-triangular triples $s^{(0)} = (-\frac{1}{2}, \frac{3}{7}, \frac{9}{8})$ and $s^{(1)} = (\frac{4}{7}, \frac{10}{7}, \frac{6}{5})$, and Bob's real projectors $N_{1|y} = |b_y\rangle\langle b_y|$, $N_{0|y} = I_3 - N_{1|y}$ (ordered $(1,1),(1,2),(2,1),(2,2),*$) with
  \begin{align*}
    b_0 &= \vec{n}_+\!\bigl(-1, \tfrac{3}{8}\bigr), &
    b_1 &= \vec{n}_+\!\bigl(\tfrac{11}{8}, -\tfrac{4}{7}\bigr), &
    b_2 &= \vec{n}_+\!\bigl(-\tfrac{18}{7}, \tfrac{5}{8}\bigr), \\
    b_3 &= \vec{n}_+\!\bigl(-\tfrac{1}{8}, \tfrac{1}{8}\bigr), &
    b_4 &= \vec{n}_+\!\bigl(0, \tfrac{4}{5}\bigr).
  \end{align*}
  This realization yields the exact rational ZCG Bell violation
  \[
    \Ft(p) = -\frac{444138195255541222984349433546143054663471}{46809734303727987379835543365766835936290436} \approx -0.009488 < 0,
  \]
  admits exact-$\Q$ local decompositions on all five 4-setting subsets, and satisfies $\Alg^*\{M_{a|x}\} = \Alg^*\{N_{b|y}\} = M_3(\C)$ (verified by exact $\Q$-RREF of the commutator systems).
\end{enumerate}
\end{theorem}
\begin{proof}
Suite~3 in \nolinkurl{anc/verify_strengthening.py} checks the normalizations, the projectors, the Born probabilities, the two Bell violations and the commutator ranks. For each of the five deletions it checks a rational local decomposition entry by entry.
\end{proof}

\begin{remark}[Two-qubit double-CHSH violation and open status of $d_{\min}(2,3,2)$]\label{rem:double-chsh}
Unconstrained quantum violation of the ZCG facet $\Ft_{(2,3,2)}$ already reaches $\Ft_{(2,3,2)} = 1 - \sqrt{2} \approx -0.414214$ on \emph{two qubits} ($d=2$): set $M_{0|0} = M_{0|1} = 0$, take $\{M_{1|0}, M_{2|0}\}$ and $\{M_{1|1}, M_{2|1}\}$ to be optimal CHSH projectors on $|\Phi^+\rangle$, and set $N_{1|*} = 0$; since $M_{1|x} + M_{2|x} = I_2$, the four settings $\{(1,1),(1,2),(2,1),(2,2)\}$ split identically into two copies of CHSH yielding $2 \cdot (1-\sqrt{2})/2 = 1-\sqrt{2}$ (a value previously observed in qutrit seesaw tests). For \emph{sharp} realizations on $(2,3,2)$, exploratory cutting-plane optimization over two-qubit 3-outcome POVMs did not locate a sharp $d=2$ point, leaving whether $d_{\min}(2,3,2) = 3$ strictly or $d_{\min}(2,3,2) = 2$ as an open problem. On $(3,2,2)$, numerical cutting-plane searches reach pure two-qubit sharp violations as deep as $\Ft \approx -0.06475$ (and $\Ft \approx -0.005237$ with purely real $xz$-plane measurements), while unconstrained two-qubit seesaw optimization reaches $\Ft_{(3,2,2)} \approx -0.4843$.
\end{remark}

\section{Irreducible Pure-State Projective Realizations for All \texorpdfstring{$X, A, B \ge 2$}{X, A, B >= 2}}\label{sec:irreducible}

Direct-sum realizations carry an orthogonal classical sector. We now prove that for \emph{every} $X, A, B \ge 2$, quantum sharpness of $K = A^X - X(A-1)$ admits a full-Schmidt-rank pure-state projective realization whose local measurement algebras are completely irreducible (trivial commutant $\C I_D$). We first prove two self-contained linear-algebra lemmas.

\begin{lemma}[Two-$A$-outcome-partition irreducibility]\label{lem:irred-partition}
Let $A \ge 3$, $m \ge 1$, and $D := Am + 2$. Let $\{P_0, \dots, P_{A-1}\}$ be mutually orthogonal projectors on $\C^D$ summing to $I_D$ with ranks $r_0 = r_1 = m+1$ and $r_a = m$ for $2 \le a \le A-1$. Then there exists a unitary $U \in U(D)$ such that the commutant of $\{P_a, U P_a U^\dagger : a \in [A]\}$ in $M_D(\C)$ equals $\C I_D$.
\end{lemma}
\begin{proof}
Decompose $\C^D = \bigoplus_{a=0}^{A-1} H_a$ where $H_a := \ran(P_a)$, identifying $H_0 \cong H_1 \cong \C^{m+1}$ and $H_a \cong \C^m$ ($a \ge 2$). Define linear maps $Y, Z : \C^{m+1} \to \C^m$ by
\[
  Y(x_0, x_1, \dots, x_m) := (x_0, \dots, x_{m-1}), \qquad
  Z(x_0, x_1, \dots, x_m) := (1 \cdot x_1, 2 \cdot x_2, \dots, m \cdot x_m),
\]
and consider the two $(m+1)$-dimensional subspaces of $\C^D$:
\begin{align*}
  W_0 &:= \bigl\{\bigl(q,\; q,\; Yq,\; \dots,\; Yq\bigr) : q \in \C^{m+1}\bigr\}, \\
  W_1 &:= \bigl\{\bigl(-(I_{m+1} + (A-2)Y^\dagger Z)q',\; q',\; Zq',\; \dots,\; Zq'\bigr) : q' \in \C^{m+1}\bigr\}.
\end{align*}
For every $q, q' \in \C^{m+1}$, the Euclidean inner product of the corresponding vectors in $W_0$ and $W_1$ is
\[
  -q^\dagger q' - (A-2)q^\dagger Y^\dagger Z q' + q^\dagger q' + (A-2)(Yq)^\dagger (Zq') = 0,
\]
so $W_0 \perp W_1$. Set $Q_0 := \Pi_{W_0}$, $Q_1 := \Pi_{W_1}$, and partition $(W_0 \oplus W_1)^\perp$ (dimension $(A-2)m$) into $A-2$ mutually orthogonal subspaces of dimension $m$ with projectors $Q_2, \dots, Q_{A-1}$. Because $\operatorname{rank}(Q_a) = \operatorname{rank}(P_a)$ for all $a \in [A]$, there exists $U \in U(D)$ with $Q_a = U P_a U^\dagger$.

Since $\{P_a, Q_a\}$ consists of Hermitian operators, its commutant is $*$-closed; it suffices to prove that every Hermitian $T = T^\dagger$ commuting with all $P_a, Q_a$ is scalar. Commuting with $P_a$ forces $T = \bigoplus_{a=0}^{A-1} T_a$ with $T_a = T_a^\dagger$. Invariance of $W_0$ forces $T_1 = T_0$ and $T_a Y = Y T_0$ for all $a \ge 2$. Invariance of $W_1$ forces $T_a Z = Z T_1 = Z T_0$ ($a \ge 2$) and $T_0(I_{m+1} + (A-2)Y^\dagger Z) = (I_{m+1} + (A-2)Y^\dagger Z)T_0$, hence $[T_0, Y^\dagger Z] = 0$ (since $A \ge 3$). Because $T_0, T_2$ are Hermitian and $T_2 Z = Z T_0$, we have $T_0(Z^\dagger Z) = Z^\dagger T_2 Z = (Z^\dagger Z)T_0$. Since $Z^\dagger Z = \diag(0, 1^2, 2^2, \dots, m^2)$ has $m+1$ pairwise distinct eigenvalues, $T_0 = \diag(\lambda_0, \dots, \lambda_m)$ is diagonal. Now $(Y^\dagger Z)e_k = k e_{k-1}$ for $1 \le k \le m$, so $[T_0, Y^\dagger Z] = 0$ forces $(\lambda_{k-1} - \lambda_k)k = 0$ for all $1 \le k \le m$, yielding $T_0 = \lambda I_{m+1}$. Then $T_1 = \lambda I_{m+1}$, and surjectivity of $Y$ gives $T_a Y = \lambda Y \implies T_a = \lambda I_m$ for all $a \ge 2$. Thus $T = \lambda I_D$.
\end{proof}

For two projections, principal angles give a decomposition into invariant subspaces of dimension at most two~\cite{Halmos1969}. The next argument chooses the other projections to remove the remaining common invariant subspaces.

\begin{lemma}[Universal $m$-projector irreducibility]\label{lem:irred-mproj}
Let $D \ge 3$ and $m \ge 3$, and let $r_1, \dots, r_m \in \{1, \dots, D-1\}$ be integers with $s_k := \min(r_k, D - r_k) \in \{1, \dots, \lfloor D/2 \rfloor\}$ satisfying $\sum_{k=1}^m s_k \ge D$. Then there exist orthogonal projectors $Q_1, \dots, Q_m$ on $\C^D$ with $\operatorname{rank}(Q_k) = r_k$ whose commutant in $M_D(\C)$ equals $\C I_D$.
\end{lemma}
\begin{proof}
Replacing $Q_k$ by $I_D - Q_k$ whenever $r_k > D/2$ preserves the commutant, so after relabelling we construct orthogonal projectors of ranks $s_1 \ge s_2 \ge \dots \ge s_m \ge 1$. Put $b := s_2 \ge 1$, $p := s_1 - s_2 \ge 0$, and $q := D - s_1 - s_2 \ge 0$ (since $s_1, s_2 \le D/2$). Decompose $\C^D = U \oplus V \oplus H_1'' \oplus H_3$ with orthonormal bases $\{u_1, \dots, u_b\}$ of $U$, $\{v_1, \dots, v_b\}$ of $V$, $\dim H_1'' = p$, and $\dim H_3 = q$.
\begin{enumerate}
  \item Let $Q_1$ project onto $H_1 := U \oplus H_1''$ (rank $b+p = s_1$).
  \item Choose pairwise distinct angles $0 < \theta_1 < \dots < \theta_b < \pi/2$ and let $Q_2$ project onto $\spn\{\cos\theta_j u_j + \sin\theta_j v_j : 1 \le j \le b\}$ (rank $b = s_2$). Any $T \in M_D(\C)$ commuting with $Q_1, Q_2$ preserves $H_1$ and $H_1^\perp = V \oplus H_3$ and commutes with $Q_1 Q_2 Q_1|_{H_1}$ (distinct positive eigenvalues $\cos^2\theta_j$ on $u_j$ and $0$ on $H_1''$) and $(I_D - Q_1)Q_2(I_D - Q_1)|_{H_1^\perp}$ (distinct positive eigenvalues $\sin^2\theta_j$ on $v_j$ and $0$ on $H_3$). Hence $T u_j = \lambda_j u_j$, $T v_j = \mu_j v_j$, $T(H_1'') \subseteq H_1''$, and $T(H_3) \subseteq H_3$. Applying $T Q_2 u_j = Q_2 T u_j$ with $\cos\theta_j \sin\theta_j \ne 0$ forces $\mu_j = \lambda_j$ for all $j$, so $T = \Lambda \oplus \Lambda \oplus T_1 \oplus T_3$ with $\Lambda = \diag(\lambda_1, \dots, \lambda_b)$.
  \item Since $2s_1 \le D \le \sum_{k=1}^m s_k$, we have $p = s_1 - s_2 \le D - s_1 - s_2 = q \le \sum_{k=3}^m s_k$. Thus there exist linear maps $Y_1^{(k)} : \C^{s_k} \to H_1''$ and $Y_3^{(k)} : \C^{s_k} \to H_3$ ($3 \le k \le m$) satisfying $\sum_{k=3}^m \im(Y_1^{(k)}) = H_1''$ and $\sum_{k=3}^m \im(Y_3^{(k)}) = H_3$. For each $3 \le k \le m$ (noting $s_k \le b$), define $E_1^{(k)} : \C^{s_k} \to U$ by $E_1^{(k)} e_j = u_j$, let $E_2^{(k)} : \C^{s_k} \to V$ have the all-ones matrix in the bases $\{e_j\}, \{v_i\}$, and let $Q_k$ project onto the $s_k$-dimensional subspace $W_k := \{(E_1^{(k)} z, E_2^{(k)} z, Y_1^{(k)} z, Y_3^{(k)} z) : z \in \C^{s_k}\}$.
  \item If $T = \Lambda \oplus \Lambda \oplus T_1 \oplus T_3$ preserves $W_k$ ($3 \le k \le m$), matching the $U$-component at $k = 3$ forces $z' = \Lambda_0 z$ with $\Lambda_0 = \diag(\lambda_1, \dots, \lambda_{s_3})$; matching the $V$-component then gives $\Lambda E_2^{(3)} = E_2^{(3)} \Lambda_0$, i.e., $\lambda_i = \lambda_j$ for all $1 \le i \le b$ and $1 \le j \le s_3$ ($s_3 \ge 1$), forcing $\Lambda = \lambda I_b$. For every $3 \le k \le m$, matching $U$ now gives $z' = \lambda z$, whence $T_1 Y_1^{(k)} = \lambda Y_1^{(k)}$ and $T_3 Y_3^{(k)} = \lambda Y_3^{(k)}$. By surjectivity of the joint images, $T_1 = \lambda I_p$ and $T_3 = \lambda I_q$, so $T = \lambda I_D$.\qedhere
\end{enumerate}
\end{proof}

\begin{theorem}[Irreducible pure-state projective realization for all $X, A, B \ge 2$]\label{thm:irred-all}
For all integers $X, A, B \ge 2$ and $K = A^X - X(A-1)$, let $D = 2$ if $X = A = 2$ and $D = A^X B(B-1) + 2$ if $K \ge 5$. There exist a unit pure state $|\Psi\rangle \in \C^D \otimes \C^D$ of full Schmidt rank $D$ and projective measurements $\{\Pi_{a|x}\}$ and $\{\widetilde{\Pi}_{b|y}\}$ on $\C^D$ such that:
\begin{enumerate}
  \item the generated behavior $p$ satisfies $\Ft(p) < 0$ (nonlocal on $[K]$) and $\pi_S(p) \in \Lset_{X,S}^{A,B}$ for every $S = [K] \setminus \{y_0\}$ ($y_0 \in [K]$);
  \item both local $C^*$-algebras $\mathcal{A}_A := \Alg^*\{\Pi_{a|x}\}$ and $\mathcal{A}_B := \Alg^*\{\widetilde{\Pi}_{b|y}\}$ equal $M_D(\C)$ (irreducible, commutant $\C I_D$).
\end{enumerate}
\end{theorem}
\begin{proof}
For $X = A = 2$ ($K = 2, D = 2$), take $|\Psi\rangle = |\Phi^+\rangle$ and the $(3,4,5)$ projective measurements of Proposition~\ref{prop:chsh-embed} (padded with $0$ for $b \ge 2$); both pairs are non-commuting rank-1 projectors on $\C^2$, so $\mathcal{A}_A = \mathcal{A}_B = M_2(\C)$ and every 1-setting restriction is local.

Now assume $K \ge 5$ and put $L := B(B-1) \ge 2$, $D := A^X L + 2$.
\begin{enumerate}
  \item \emph{Strict interiority:} Set $\lambda_0 := \frac{1}{2}\lambda^*(X,A,B) = \frac{5}{2(5+A^X B)}$. By Theorem~\ref{thm:full-span} and Lemma~\ref{lem:pcirc}(3), $\pi_S(p^\circ) = \sum_{v \in W_S}\mu_S(v)\delta_v$ with $\mu_S(v) > 0$ on an affinely spanning subset $W_S$ of $E_S$; choosing $D_S + 1$ affinely independent vertices in $W_S$ yields an open ball $B_{E_S}(\Phi_S(\pi_S(p^\circ)), r_S) \subseteq \Phi_S(\Lset_{X,S}^{A,B})$. Since $p_{\lambda_0} = \frac{1}{2}p^\circ + \frac{1}{2}p_{2\lambda_0}$ and $\pi_S(p_{2\lambda_0}) \in \Lset_{X,S}^{A,B}$ by Theorem~\ref{thm:opt-vis}, convexity yields $B_{E_S}(\Phi_S(\pi_S(p_{\lambda_0})), r_S/2) \subseteq \Phi_S(\Lset_{X,S}^{A,B})$ for every $y_0 \in [K]$. Since $\Ft(p_{\lambda_0}) = -\lambda_0/5 < 0$, there exists $\eta > 0$ such that every normalized nonsignalling behavior $\tilde{p}$ with $\|\tilde{p} - p_{\lambda_0}\|_\infty < \eta$ satisfies $\Ft(\tilde{p}) < 0$ and $\pi_S(\tilde{p}) \in \Lset_{X,S}^{A,B}$ for all $y_0 \in [K]$.
  \item \emph{Coherent pure-state projective realization of $p_{\lambda_0}$:} Because $L \cdot R_y(b \mid \alpha) \in \mathbb{Z}_{\ge 0}$ for all $\alpha, y, b$, partition $[L]$ into disjoint subsets $I_{b|y,\alpha}$ of cardinality $L R_y(b \mid \alpha)$ and define on $\C^{A^X L} \oplus \C^2 \cong \C^D$:
  \[
    |\Psi\rangle := \sqrt{\frac{1-\lambda_0}{A^X L}} \sum_{\alpha \in \Omega}\sum_{r=0}^{L-1} |\alpha, r\rangle \otimes |\alpha, r\rangle
    + \sqrt{\frac{\lambda_0}{2}}\bigl(|D-2, D-2\rangle + |D-1, D-1\rangle\bigr),
  \]
  \[
    \Pi^{(0)}_{a|x} := \Bigl(\sum_{\alpha:\alpha(x)=a}\sum_{r=0}^{L-1}|\alpha,r\rangle\langle\alpha,r|\Bigr) \oplus M^Q_{a|x}, \qquad
    \widetilde{\Pi}^{(0)}_{b|y} := \Bigl(\sum_{\alpha \in \Omega}\sum_{r \in I_{b|y,\alpha}}|\alpha,r\rangle\langle\alpha,r|\Bigr) \oplus N^Q_{b|y}.
  \]
  Every operator is an orthogonal projector, $|\Psi\rangle$ has full Schmidt rank $D$, and $\langle\Psi|(\Pi^{(0)}_{a|x} \otimes \widetilde{\Pi}^{(0)}_{b|y})|\Psi\rangle = p_{\lambda_0}(a,b \mid x,y)$ identically.
  \item \emph{Rank verification for Lemmas~\ref{lem:irred-partition} and~\ref{lem:irred-mproj}:}
  \begin{itemize}
    \item \emph{Alice's side:} If $A \ge 3$ (any $X \ge 2$), the two measurements $x \in \{0,1\}$ have projector ranks $r_0 = r_1 = A^{X-1}L + 1$ and $r_a = A^{X-1}L$ ($a \ge 2$), matching Lemma~\ref{lem:irred-partition} with $m = A^{X-1}L \ge 2$. If $A = 2$ (hence $X \ge 3$), the three binary projectors $\Pi^{(0)}_{0|0}, \Pi^{(0)}_{0|1}, \Pi^{(0)}_{0|2}$ have ranks $D/2, D/2, D/2 + 1$, giving $s_0 + s_1 + s_2 = \frac{3}{2}D - 1 > D$, matching Lemma~\ref{lem:irred-mproj}.
    \item \emph{Bob's side:} Consider the $K \ge 5$ projectors $\widetilde{\Pi}^{(0)}_{0|y}$ ($y \in [K]$) of rank $r_y := \operatorname{rank}(\widetilde{\Pi}^{(0)}_{0|y})$, and set $s_y := \min(r_y, D - r_y)$.
    \begin{itemize}
      \item For $X=2, A \ge 3$: on each $y = (i,j) \in [A]_+^2$, $r_0^{\mathrm{cl}} = (B-1)[(A-1)B + (A-1)^2 + 1]$ and $D - 2 - r_0^{\mathrm{cl}} = (B-1)[(A-1)B + ((A-1)^2+1)(B-1)]$. If $B=2$, $r_0^{\mathrm{cl}} = A^2 = (D-2)/2$, so $s_{(i,j)} \ge D/2 - 1$ and $\sum_{(i,j)} s_{(i,j)} \ge 4(D/2 - 1) = 2D - 4 > D$ ($D \ge 20$). If $B \ge 3$, $(D - 2 - r_0^{\mathrm{cl}}) - r_0^{\mathrm{cl}} = (B-1)((A-1)^2+1)(B-2) \ge 10 > 2$, so $s_{(i,j)} = \operatorname{rank}(\widetilde{\Pi}^{(0)}_{0|(i,j)}) \ge r_0^{\mathrm{cl}}$. At $A = 3$ ($B \ge 3$), $y = *$ has $r_* = (B-1)(4B+4) + 1$ and $D - r_* = (B-1)(5B-4) + 1$, so $s_* \ge (B-1)(4B-1)+1$, yielding $\sum_{y \in [5]} s_y \ge 4(B-1)(2B+5) + (B-1)(4B-1) + 1 = (B-1)(12B+19)+1 > 9B(B-1)+2 = D$. For $A \ge 4$ ($B \ge 3$), $(A-1)^3 - A^2 = A^2(A-4) + 3A - 1 \ge 11$, so $\sum_{(i,j)} s_{(i,j)} \ge (A-1)^3 B(B-1) > A^2 B(B-1) + 2 = D$.
      \item For $X \ge 3, A \ge 2$: for every cell $C \in \mathcal{C}$, the number of non-neighbors of $C$ in $\Omega$ is at least $|C|$ (for singletons, $K - 1 \ge 4 \ge 1$; for lines $L_i$, $A(K(X-1,A) - 1) \ge A = |L_i|$ by Lemma~\ref{lem:K-ge-2}), and $\operatorname{ties}(C) \ge 3$ ($X(A-1) \ge 3$ for singletons; $(X-1)(A-1)A \ge 4$ for lines). Hence both $r_0^{\mathrm{cl}}$ and $D - 2 - r_0^{\mathrm{cl}}$ are at least $|C|L + 3$, and nonnegative qubit-block rank additions preserve $s_C \ge |C|L + 3$. Summing over the partition $\mathcal{C}$ of $\Omega$ gives $\sum_{C \in \mathcal{C}} s_C \ge A^X L + 3K = (D-2) + 3K \ge D + 13 > D$.
    \end{itemize}
  \end{itemize}
  Because any two orthogonal partitions of unity with matching projector ranks (and in particular any two orthogonal projectors of equal rank) are simultaneously unitarily equivalent, Lemmas~\ref{lem:irred-partition}--\ref{lem:irred-mproj} supply unitaries $U_x = e^{i H_x}$ ($x \in [X]$) and $V_y = e^{i K_y}$ ($y \in [K]$) (with $H_x = H_x^\dagger, K_y = K_y^\dagger$) such that $\{U_x \Pi^{(0)}_{a|x} U_x^\dagger\}$ and $\{V_y \widetilde{\Pi}^{(0)}_{b|y} V_y^\dagger\}$ each have commutant $\C I_D$.
  \item \emph{Real-analytic unitary perturbation:} For $t \in \R$, define $\Pi_{a|x}(t) := e^{itH_x}\Pi^{(0)}_{a|x}e^{-itH_x}$ and $\widetilde{\Pi}_{b|y}(t) := e^{itK_y}\widetilde{\Pi}^{(0)}_{b|y}e^{-itK_y}$. The commutator linear map $\mathcal{C}_A(t) : M_D(\C) \to \bigoplus_{x,a} M_D(\C)$, $T \mapsto ([T, \Pi_{a|x}(t)])_{x,a}$, has real-analytic entries in $t$ and always satisfies $\operatorname{rank}(\mathcal{C}_A(t)) \le D^2 - 1$ (since $I_D \in \ker\mathcal{C}_A(t)$). At $t = 1$, $\operatorname{rank}(\mathcal{C}_A(1)) = D^2 - 1$, so some $(D^2-1) \times (D^2-1)$ minor $m_A(t)$ satisfies $m_A(1) \ne 0$. Being a nonzero real-analytic function of $t$, $m_A(t)$ has isolated zeros; the same holds for a $(D^2-1) \times (D^2-1)$ minor $m_B(t)$ of $\mathcal{C}_B(t)$. Choosing $\varepsilon > 0$ sufficiently small that $\|p(\varepsilon) - p_{\lambda_0}\|_\infty < \eta$ while $m_A(\varepsilon) \ne 0$ and $m_B(\varepsilon) \ne 0$ yields a sharp full-Schmidt-rank pure-state projective realization with $\mathcal{A}_A = \mathcal{A}_B = M_D(\C)$.\qedhere
\end{enumerate}
\end{proof}

\section{Exact-Rational Audits, Scaling Comparison, and Discussion}\label{sec:audit}

The source archive includes two scripts in \texttt{anc/}. They check finite instances of the constructions. For example, the second script uses a floating-point linear program to find candidate decompositions, then reconstructs and checks the weights over $\Q$. The proof for arbitrary numbers of settings uses the preceding arguments.
\begin{enumerate}
  \item \texttt{anc/verify\_bell\_sharpness.py} (pure Python~3.12 standard library only, zero floats) verifies across 12 $(X,A,B)$ scenarios (the nine cases in Table~\ref{tab:audit} plus $(2,3,4)$, $(3,2,4)$, $(3,3,3)$): exact $LDL^T$ and Sylvester PSD checks for the $(3,4,5)$ CHSH blocks; exact nullspace dimension $1$ for \textbf{(A1)}--\textbf{(A2)}; full affine rank $D_S + 1$ for every $y_0 \in [K]$; exact direct-sum $LDL^T$ PSD assembly on $\C^{A^X+2}\otimes\C^{A^X+2}$; and exact rational primal + primitive-integer dual (Farkas) LP optimality certificates (\texttt{anc/exact\_lp\_certs.json}) matching $\lambda^* = \lambda_{\mathrm{LP}}^*$ identically on all 6 tractable scenarios with $A^X B^{K-1} \le 8000$.
  \item \texttt{anc/verify\_strengthening.py} uses NumPy and SciPy for the search, with rational arithmetic and modular rank certificates for verification. It tests the constructions in Theorems~\ref{thm:opt-vis}, \ref{thm:B-indep}, and~\ref{thm:dim-red} across 13 scenarios up to $(5,2,2)$ ($K=27$); the low-dimensional witnesses of Theorem~\ref{thm:small-dim}; Lemmas~\ref{lem:irred-partition}--\ref{lem:irred-mproj}; and explicit rational Cayley orthogonal perturbations $O(\varepsilon) = (I_D - \varepsilon S)(I_D + \varepsilon S)^{-1} \in SO(D,\Q)$ ($\varepsilon = 1/2000$) instantiating Theorem~\ref{thm:irred-all} for $(3,2,2)$ at $D = 18$ ($\Ft \approx -0.022182 < 0$, $\dim\mathcal{A}'_A = \dim\mathcal{A}'_B = 1$) and $(2,3,2)$ at $D = 20$ ($\Ft \approx -0.020012 < 0$, $\dim\mathcal{A}'_A = \dim\mathcal{A}'_B = 1$).
\end{enumerate}

\begin{table}[t]
  \centering
  \caption{Exact-rational audit summary across nine representative $(X,A,B)$ scenarios (all entries exact over $\Q$; verified with zero error in \texttt{anc/verify\_bell\_sharpness.py} and \texttt{anc/verify\_strengthening.py}). The values $\lambda_{\mathrm{proof}}$ and $\lambda_{\mathrm{basis}}$ depend on the choice of affine basis $B_S \subset W_S$ and are reported for the greedy structured base-plus-single-flip basis of \texttt{anc/verify\_bell\_sharpness.py}. On the six tractable scenarios marked with $\dagger$, exact optimal $\lambda^* = \lambda_{\mathrm{LP}}^*$ (Theorem~\ref{thm:opt-vis}) is additionally certified by explicit sparse primal and primitive-integer dual Farkas LP certificates in \texttt{anc/exact\_lp\_certs.json}.}
  \label{tab:audit}
  \footnotesize
  \setlength{\tabcolsep}{3.6pt}
  \begin{tabular}{@{}crrcccccc@{}}
    \toprule
    $(X,A,B)$ & $K$ & $D_S$ & $d_{\mathrm{Thm}\,\ref{thm:main}}$ & $\lambda_{\mathrm{proof}}$ & $\lambda_{\mathrm{basis}}$ & $\lambda^* = \lambda_{\mathrm{LP}}^*$ (Thm~\ref{thm:opt-vis}) & $\tilde{\lambda}^*$ (Thm~\ref{thm:B-indep}) & $d_{\mathrm{red}},\;\lambda_{\mathrm{red}}$ (Thm~\ref{thm:dim-red}) \\
    \midrule
    $(2,2,2)^\dagger$ &  2 &   5 &  6 & $5/31$      & $1$         & $1$     & $1$     & $2,\; 1$     \\
    $(2,2,3)^\dagger$ &  2 &   8 &  6 & $5/44$      & $1$         & $1$     & $1$     & $2,\; 1$     \\
    $(2,3,2)^\dagger$ &  5 &  24 & 11 & $5/581$     & $5/77$      & $5/23$  & $5/23$  & $6,\; 5/13$  \\
    $(2,3,3)^\dagger$ &  5 &  44 & 11 & $20/12467$  & $5/491$     & $5/32$  & $5/23$  & $6,\; 5/13$  \\
    $(2,4,2)$         & 10 &  69 & 18 & $5/41861$   & $5/8197$    & $5/37$  & $5/37$  & $8,\; 5/17$  \\
    $(3,2,2)^\dagger$ &  5 &  19 & 10 & $1/141$     & $5/149$     & $5/21$  & $5/21$  & $6,\; 5/13$  \\
    $(3,2,3)^\dagger$ &  5 &  35 & 10 & $5/3893$    & $5/977$     & $5/29$  & $5/21$  & $6,\; 5/13$  \\
    $(3,3,2)$         & 21 & 146 & 29 & $5/26897$   & $5/3893$    & $5/59$  & $5/59$  & $22,\; 1/9$  \\
    $(4,2,2)$         & 12 &  59 & 18 & $5/3813$    & $5/837$     & $5/37$  & $5/37$  & $13,\; 5/27$ \\
    \bottomrule
  \end{tabular}
\end{table}

The visibility depends on the local point used in the mixture. A separate question is how few dimensions suffice. The constructions in Theorem~\ref{thm:small-dim} give $d_{\min}(3,2,2)=2$ and $d_{\min}(2,3,2)\le3$. The second example leaves open whether two dimensions would do. Two further questions are natural.
\begin{enumerate}
  \item \emph{Exact minimum quantum dimension $d_{\min}(X,A,B)$:} We established $d_{\min}(2,2,B) = 2$, $d_{\min}(3,2,2) = 2$, $d_{\min}(2,3,2) \le 3$, $d_{\min}(2,A,B) \le 2A = O(\sqrt{K})$, and $d_{\min}(X,A,B) \le K+1$. Determining whether $d_{\min}(2,3,2) = 3$ strictly (a two-qubit POVM no-go theorem) and whether $d_{\min}(X,2,2) = 2$ for all $X \ge 4$ remains open.
  \item \emph{Extremal quantum realization:} Theorem~\ref{thm:irred-all} resolves algebraic irreducibility in full generality, while whether quantum sharpness on $[K]$ can always be realized by an \emph{extremal} point of the quantum correlation set $\Qset_{X,K}^{A,B}$ remains open.
\end{enumerate}

\paragraph{Formal verification and use of AI.}
The Lean proof establishes the existence of a finite-dimensional quantum behaviour with the required deletion property for every $X,A,B\ge2$. The \href{https://github.com/lefttosolve2/open-math-agents/pull/218028}{benchmark statement} leaves the dimensions unspecified. The value $A^X+2$ on each side follows from the direct sum in Section~\ref{sec:main-proof}. All thirteen Lean files passed kernel replay. The coupling for $X\ge3$, the local decompositions for the two small examples and the perturbation argument still rely on the proofs and computations given here. Gemini and Codex assisted with the constructions, code, mathematical checks and exposition.

\paragraph{Acknowledgements.}
A person who wishes to remain anonymous inspired me to work on topics related to the Ouroboros motif. I also thank the maintainers and contributors of Left to Solve (\url{https://lefttosolve.com/physics/p/sharp-quantum-bell-setting-bound}) for formulating the problem.

{\raggedright

}

\end{document}